\documentclass[a4paper,USenglish,cleveref, thm-restate]{lipics-v2021}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{xcolor}

\hypersetup{
  pdftitle={Equivalence of Deterministic Hierarchical State Machines and Algebraic Branching Programs},
  pdfsubject={},
  pdfkeywords={hierarchical automata, equivalence, Moore Bound Conjecture, polynomial identities, Bogdanov--Wee}
}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PI}{\operatorname{PI}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\coRP}{\mathsf{coRP}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\PTIME}{\mathsf{P}}
\newcommand{\TOWER}{\mathsf{TOWER}}
\newcommand{\ABP}{\operatorname{ABP}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\def\set#1{{\{ #1 \}}}

\title{Equivalence of Deterministic Hierarchical State Machines and Algebraic Branching Programs}
\titlerunning{Equivalence of Hierarchical State Machines via ABPs}
\hideLIPIcs
\author{A.R. Balasubramanian}{MPI for Software Systems}{}{}{}
\author{Rupak Majumdar}{MPI for Software Systems}{}{}{}
\authorrunning{A.R.~Balasubramanian and R.~Majumdar}
\ccsdesc[500]{Theory of computation~Formal languages and automata theory}
\keywords{hierarchical automata, equivalence, polynomial identities, algebraic branching programs}

\begin{document}
\maketitle

\begin{abstract}
The equivalence problem for deterministic hierarchical state machines (DHSM) is
known to be $\PTIME$-hard and in $\PSPACE$, but its exact complexity
remains open. We take an algebraic approach to this problem and connect
it to polynomial identities in matrix algebras. We introduce the
\emph{Moore Bound conjecture}: the polynomial-identity (PI) index of
every nonzero series produced by a $W$-state deterministic binary
Moore machine with rational outputs is at most
$C(\log_2(W+1))^r$, for universal constants $C,r$.
Under this conjecture, we show that the equivalence problem for DHSMs is in $\coRP$.
The Moore Bound conjecture connects deterministic state machines to 
algebraic complexity theory.
The characteristic-zero algebraic branching program formulation of
the Bogdanov--Wee Conjecture states that every nonzero
polynomial identity for $k\times k$ rational matrices requires an
algebraic branching program with at least $2^{ck}$ vertices for some
universal constant $c>0$.
It implies the Moore Bound conjecture with $r=1$.

We make progress in improving bounds of the Bogdanov--Wee conjecture: 
we show an unconditional $2^{2^{\Omega(\sqrt{\log k})}}$ lower
bound on the number of vertices of any algebraic branching program
required for such an identity. 
We prove this by showing that every nonzero polynomial computed by an $s$-vertex algebraic branching
program over a field of characteristic zero has a nonzero evaluation
on matrices of order at most $2^{O((\log\log s)^2)}$.

As a consequence, we get a $2^{O((\log\log W)^2)}$ upper bound on the PI index of any
deterministic Moore machine with $W$ states and rational outputs and 
a one-sided randomized \emph{quasi}-polynomial algorithm for the equivalence problem of binary DHSMs.
We also give an explicit family of binary deterministic signed-output
Moore machines for which the PI-index grows as
$\log_2 W_k-O(\log\log W_k)$, even though their series have finite support.

The resolution of the full conjectures remains open.
\end{abstract}

\section{Introduction}

A deterministic hierarchical state machine (DHSM), also called a
deterministic hierarchical automaton, shares finite-state modules
through a directed acyclic call graph. Local control may contain cycles.
Hierarchy can make a regular language exponentially more succinct to
describe, while still permitting efficient computations such as
reachability.
Alur and Yannakakis~\cite{AY01} studied model checking for hierarchical
state machines. Recursive extensions were studied by Benedikt,
Godefroid, and Reps~\cite{BGR01}, and developed in the joint journal
paper by Alur, Benedikt, Etessami, Godefroid, Reps, and
Yannakakis~\cite{ABEGRY05}.
For deterministic hierarchical language equivalence, the known bounds
are $\PTIME$-hardness and membership in $\PSPACE$, as reported in
Alur's survey~\cite[Section~3.2]{Alur03}. The $\PSPACE$ upper bound
searches the product of the exponentially larger finite-state
expansions implicitly, storing configurations without constructing the
full expansions. Closing this complexity gap remains open. In contrast,
language inclusion is $\PSPACE$-complete~\cite{Alur03}.

We study the equivalence problem through the lens of noncommutative formal series. 
The characteristic series $\chi_L$ of a language $L$ assigns coefficient $1$ to words
in $L$ and $0$ to other words. 
Two deterministic machines are equivalent exactly when the difference of their characteristic series is zero.
Since these series are non-commutative, we cannot expect to simply evaluate the series by plugging in
random numbers: for example, scalar substitution identifies $xy$ and $yx$ by commutativity, so the nonzero
polynomial $xy-yx$ always evaluates to zero if we substitute by scalars. 

However, substituting matrices for letters yields an efficiently computable fingerprint of a DHSM.
The question then is, how large the matrices must be to distinguish unequal languages with high probability.
The difficulty is cancellation between distinct words after substitution.
Larger matrices can also fail to distinguish a nonzero polynomial: the binary specialization
$[[x,y]^2,y]$ of the Wagner-Hall identity \cite[Eq.~(2)]{Drensky21}
vanishes on all $2\times2$ matrices, where $[A,B]=AB-BA$ is the commutator.
If the difference of the characteristic series is an identity over $k\times k$ matrices, then 
the algorithm may mistakenly believe two different languages are the same because every random
choice of matrices would lead to zero.

For example, take the finite languages
\[
 \begin{aligned}
 L_+=\{xyxyy,\ yxyyx,\ yyxxy\},\quad\quad
 L_-=\{xyyxy,\ yxxyy,\ yyxyx\}.
 \end{aligned}
\]
Their characteristic series satisfy
\[
 \chi_{L_+}-\chi_{L_-}=[[x,y]^2,y].
\]
Thus every $2\times2$ matrix substitution gives the same fingerprint
for these two disjoint three-word languages. Each language has a
deterministic prefix-tree automaton, so this obstruction already
occurs in loop-free automata.

Let us define some notation.
For a field $K$ and an integer $k\geq1$, let $M_k(K)$ denote the
algebra of all $k\times k$ matrices over $K$; write $M_k=M_k(\Q)$.
For a series $f$ over the binary alphabet $\{x,y\}$, its homogeneous
component $f_d$ consists of its terms indexed by words of length $d$.
The class $\PI_k$ consists of the series $f$ for which
$f_d(X,Y)=0$ for every $d\geq0$ and every pair of matrices $X,Y\in M_k$.
For $f\ne0$, define its \emph{PI-index} $\kappa(f)$ as the largest
$k\geq1$ such that $f\in\PI_k$, or $0$ if there is no such $k$.

We introduce the following algebraic conjecture.

\begin{conjecture}[Moore Bound Conjecture]\label[conjecture]{conj:moore}
There are fixed positive integers $C,r$ such that every nonzero series
$f$ produced by a $W$-state deterministic binary Moore machine with
rational outputs satisfies
\begin{equation}\label{eq:moore-bound}
 \kappa(f)\leq C\bigl(\log_2(W+1)\bigr)^r.
\end{equation}
\end{conjecture}

The Moore Bound Conjecture implies that the equivalence of binary DHSMs is in
$\coRP$. For descriptions of total size $n$ and nesting depth at most
$h$, an index bound with exponent $r$ gives detecting matrices of
dimension $O(((h+2)\log(n+2))^r)$.

The randomized algorithm always accepts equivalent inputs. On inequivalent inputs
it rejects with probability at least $3/4$. Its bit complexity is
polynomial in the description size and the chosen matrix dimension---and the Moore Bound conjecture
bounds this dimension.
The proof uses a large expanded automaton only to establish the existence of a small matrix witness but does not
explicitly construct this automaton. 
In fact, the proof of the main theorem uses only Moore machines with outputs in $\{-1,0,1\}$.

As evidence for the conjecture, we show that the Moore Bound Conjecture is implied by the Bogdanov--Wee conjecture
from algebraic complexity theory~\cite[Section~6.2]{BW05}.
We use the explicit variant from~\cite[Conjecture~2]{ACGMR23}:

\begin{conjecture}[Bogdanov--Wee, characteristic-zero ABP form]
\label[conjecture]{conj:bw}
There is a constant $c>0$ such that, for every $k\geq1$, every nonzero
polynomial identity of $M_k(\Q)$ has algebraic branching program size at least $2^{ck}$.
\end{conjecture}

The Bogdanov--Wee conjecture implies the Moore Bound Conjecture with $r=1$.
The qualitative implication below follows already from~\cite{ACGMR23};
\cref{sec:bw} explains this and gives a proof preserving states and signs.
The proof in \cref{sec:bw} gives the sharper bound $\kappa(f)\leq c^{-1}\log_2 W$.
On the other side,
we can show that there is a family of binary, deterministic, Moore machines whose outputs are in $\set{-1, 0, +1}$,
for which the $k$-th member has $O(k2^k)$ states and index exactly $k$.
Consequently the logarithmic form of the conjecture ($r=1$) would be
optimal up to the constant factor; in fact any bound
$\kappa(f)\le c\log_2 W+O(1)$ needs $c\ge1$ (\cref{sec:moore-lower}).

We do not resolve the Bogdanov--Wee conjecture, but we make substantial progress. We show:

\begin{theorem}[A Bound on ABPs]
Let $f$ be a nonzero polynomial computed by an $s$-vertex
noncommutative algebraic branching program over a field of characteristic
zero. Each edge may be labeled by a constant plus a linear combination
of the input letters. There are $k$-by-$k$ matrices over the same field,
one for each letter, such that substituting them into $f$ gives a nonzero
matrix, with $k\le 2^{O((1+\log\log(s+2))^2)}$.
\end{theorem}

Read as a lower bound, it says that every nonzero polynomial identity of $M_k(K)$
requires an ABP with $2^{2^{\Omega(\sqrt{\log k})}}$ vertices
(\cref{cor:abp-identity-size}). 
For comparison, the Amitsur--Levitzki theorem only gives a lower bound linear in $k$, 
since an ABP on $s$
vertices computes polynomials of degree below $s$.

For a $W$-state Moore machine, or any weighted
representation of dimension $W$, we immediately obtain
\[
                 \kappa(f)+1\le 2^{O((1+\log\log(W+2))^2)}.
\]
For binary DHSM equivalence, this bound gives an
unconditional one-sided randomized quasi-polynomial algorithm,
with a time bound of
$2^{O((\log n)^2)}$ for descriptions of total size $n$.
Recall that $\mathsf{coRQP}$ for the class of problems decided in
$2^{(\log n)^{O(1)}}$ bit operations by a randomized algorithm that
always accepts yes-instances and rejects each no-instance with
probability at least $3/4$. For equivalence, the yes-instances are
the pairs with equal languages.

\begin{theorem}
Equivalence of binary DHSMs is in $\mathsf{coRQP}$.
\end{theorem}

The unrestricted polylogarithmic Moore Bound Conjecture, as well as the full Bogdanov--Wee conjecture, and a $\coRP$ algorithm
for DHSM equivalence, remain open.

\subsection{Related Work}

\noindent
\emph{Automata and series.}
The hierarchical model follows~\cite{AY01,Alur03}; the recursive
extensions~\cite{BGR01,ABEGRY05} allow cyclic call dependencies,
whereas our main theorem assumes an acyclic call graph.
The equivalence of rational series and finite-dimensional linear
representations is classical Sch\"utzenberger theory~\cite{BR11}.
Matrix polynomial identities have also been used for automata
equivalence: Worrell~\cite{Worrell13} obtains randomized polynomial
time for deterministic multitape automata with a fixed number of tapes.
Arvind, Chatterjee, Datta, and Mukhopadhyay~\cite{ACDM21} give
deterministic quasipolynomial-time algorithms for that setting through
weighted automata over partially commutative monoids. These algorithms
take explicit finite automata as input; applying them to an exponential
DHSM expansion does not give a polynomial bound in its succinct size.

\smallskip
\noindent\emph{Rational identity testing.}
Hrube\v{s} and Wigderson~\cite{HW15} reduce noncommutative rational
\emph{formula} identity testing to singularity of an explicit linear
pencil, a matrix with affine-linear entries. Deterministic
polynomial-time algorithms for noncommutative rank then give
polynomial-time white-box tests~\cite{GGOW16,IQS18}.
Vol\v{c}i\v{c}~\cite{Volcic18} develops realizations by generalized
series about matrix points, including rational functions undefined
at every scalar point.
Arvind, Chatterjee, Ghosal, Mukhopadhyay, and Ramya~\cite{ACGMR23}
use this machinery and Bogdanov--Wee to obtain conditional
subexponential black-box identity tests for rational formulas of
almost logarithmic inversion height. They also give polynomial-time
rank computation for matrices whose entries have small linear
pencils, and polynomial-size pencils for inversely disjoint rational
skew circuits. The recognizable-series step in their proof is the
direct antecedent of our conditional Moore bound; see \cref{sec:bw}.
Later, Arvind, Chatterjee, and Mukhopadhyay~\cite{ACM26}
give unconditional quasipolynomial-size hitting sets for rational
formulas of arbitrary inversion height.

\smallskip
\noindent\emph{DPDA equivalence.}
\label{sec:dpda}
Decidability and complexity results for deterministic pushdown automaton (DPDA) 
equivalence follow a different line.
S\'enizergues proved decidability~\cite{Senizergues01}, Stirling gave
a primitive-recursive bound~\cite{Stirling02}, and Jan\v{c}ar's
analysis places the problem in $\TOWER$~\cite{Jancar14}. 
Extending the present approach would require an additional theorem about
deterministic algebraic series, not just rational series of finite
hierarchies.

Depth-bounded deterministic pushdown computations can be presented by
DHSMs. For example, a real-time DPDA with a supplied
global height bound $h$ has a presentation of size polynomial in its own size
and $h$: local states record the control state and current stack
symbol, a push calls the next-depth module, and a pop exposes the
return control state. Return ports can dispatch the next input letter
according to that state and the restored stack symbol. This gives
conditional randomized polynomial time for DPDA equivalence with polynomial height bounds.
For binary input, \cref{cor:jump-time} also applies unconditionally
in terms of the size of this finite hierarchy.

For an unrestricted DPDA, neither the finite expansion bound nor the
acyclic order of module summaries is available. Recursive pushdown
summaries generally satisfy nonlinear algebraic equations. For
example, the characteristic series of the binary Dyck language satisfies
\[
 S=1+xSyS.
\]
Substituting matrices gives a nonlinear equation, not the bottom-up
sequence of linear systems in \eqref{eq:solve}. Even in dimension one,
the formal solution of $S=1+xyS^2$ is algebraic and nonrational.
The ABP identity lower bound does not provide a sufficiently small
witness component representation or a polynomial-time evaluation
procedure for these recursive systems.
Accordingly, this paper derives no improved upper bound for
unrestricted DPDA equivalence from Bogdanov--Wee alone. 

Nonlinear equations need not preclude a polynomial-space approach.
Forejt, Jan\v{c}ar, Kiefer, and Worrell~\cite{FJKW14} prove a
$\PSPACE$ upper bound for unary probabilistic pushdown equivalence
by representing generating functions algebraically and using the
existential theory of the reals. This weighted result concerns a
larger unary class than the deterministic case settled in~\cite{CM14}.
Balaji, Clemente, Nosan, Shirmohammadi, and Worrell~\cite{BCNSW23}
subsequently place zeroness of multivariate commutative algebraic
series in $\coRP^{\mathsf{PP}}$. 
In \cref{app:algebraic-series} we give the polynomial-size generic-matrix
reduction to their problem, including a multiplicity-preserving DPDA
normalization. Thus equivalence modulo $\PI_k$, for a supplied
dimension $k$, can be tested in space $\poly(n,k)$.

\smallskip
\noindent\emph{Unary DPDA.}
Chistikov and Majumdar~\cite[Theorems~1 and~3]{CM14} prove that
equivalence of unary deterministic pushdown automata (DPDAs) is
$\PTIME$-complete, without a stack-height bound. They construct, in
polynomial time, two straight-line programs of total size linear in
the automaton description, generating a finite prefix and a period of
its acceptance sequence $(\one[a^i\in L])_{i\geq0}$. A straight-line
program is an acyclic grammar generating one word; comparing these
compressed ultimately periodic sequences yields their algorithm.
The polynomial-time upper bound also applies to unary DHSMs via their
pushdown presentations but also handles unbounded stack height.

Over the unary alphabet $\{a\}$, the cancellation obstruction is absent.
There is only one word of each length, so a nonzero homogeneous component
has the form $\alpha a^d$ with $\alpha\ne0$ and evaluates to $\alpha$
at $a=1$. Thus every nonzero unary series has PI-index zero: no distinct
words of a fixed length can cancel after substitution.

\section{Preliminaries}\label{sec:preliminaries}

\subsection{Words, series, and matrix identities}

An alphabet $\Sigma$ is a finite set of letters. The set $\Sigma^*$
contains all finite words, including the empty word $\eps$.
For the machines we take $\Sigma=\{x,y\}$ and use rational
coefficients. The ABP bound allows any finite alphabet and any field
$K$ of characteristic zero.

A \emph{formal series} assigns a coefficient $f(w)\in K$ to each word.
We also write $f[w]$ for this coefficient. For example, the
characteristic series $\chi_L$ of a language $L$ has coefficient one
on each word of $L$ and zero elsewhere. Grouping by length gives the
\emph{homogeneous components}
\[
       f_d=\sum_{|w|=d} f(w)\,w.
\]
Each $f_d$ is a polynomial. The whole series is a polynomial if only
finitely many words have nonzero coefficients. Multiplication concatenates
words in order, so $(fg)(w)=\sum_{uv=w} f(u)g(v)$. A series is
\emph{proper} if $f(\eps)=0$.

To evaluate a polynomial on $k$-square matrices, replace each letter
$a$ by a matrix $X_a\in M_k(K)$. Replace a word $a_1\cdots a_d$ by
$X_{a_1}\cdots X_{a_d}$ and the empty word by $I_k$. A polynomial is
a \emph{polynomial identity} of $M_k(K)$ if every such evaluation is
zero. Equivalently, since $K$ is infinite, evaluation on \emph{generic
matrices}, whose entries are independent commuting variables, gives
the zero polynomial in every entry.

For a series we test one length at a time. A formal variable $t$
records the length in the binary case:
\begin{equation}\label{eq:scaling}
        f(tX,tY)=\sum_{d\ge0} t^d f_d(X,Y).
\end{equation}
Write $f\in\PI_k$ if every $f_d$ is an identity of $M_k(K)$.
For $f\ne0$, its \emph{detecting dimension} $\nu(f)$ is the least
$k$ at which some component has a nonzero evaluation. Its \emph{PI-index}
$\kappa(f)$ is the largest $k$ with $f\in\PI_k$, or zero if scalars
already detect it. A witness works at all larger orders by padding
the letter matrices with zeros and reading the original block.
Thus $\nu(f)=\kappa(f)+1$. For example, $xy-yx$ vanishes on scalars.
With $X=\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$ and
$Y=\left(\begin{smallmatrix}0&0\\1&0\end{smallmatrix}\right)$, its
value is $\operatorname{diag}(1,-1)$. Its detecting dimension is two
and its PI-index is one.

\begin{theorem}[Amitsur--Levitzki~\cite{AL50}]\label{thm:amitsur-levitzki}
Over a field $K$ of characteristic zero, the least total degree of a
nonzero polynomial identity of $M_k(K)$ is $2k$, for every $k\ge1$.
This degree is attained by the standard polynomial in $2k$ distinct letters,
\[
 s_{2k}(z_1,\ldots,z_{2k})
   =\sum_{\sigma\in S_{2k}}\operatorname{sgn}(\sigma)\,
            z_{\sigma(1)}\cdots z_{\sigma(2k)},
\]
where $S_{2k}$ consists of all permutations of the letters. The degree
lower bound holds for every finite alphabet, including a binary one.
\end{theorem}

The direction we use is that every nonzero polynomial of degree $d<2k$
is detected in dimension $k$.
In particular, if $f_d\ne0$, then
$\nu(f)\le\lfloor d/2\rfloor+1$.

\subsection{Moore machines and linear representations}

A \emph{Moore machine} has a finite set of states $Q$, a start state
$q_0$, a transition $\delta(q,a)$ for each state and letter, and an
output $c(q)$ at each state. Reading $w$ from $q_0$ gives coefficient
$f(w)=c(\delta(q_0,w))$. In a partial machine, a missing transition
gives coefficient zero. One may complete it by sending missing
transitions to a state with output zero that loops on every letter.

A \emph{linear representation of dimension $W$} replaces the current
state by a row of $W$ numbers. It has an initial row $\lambda$, a
$W$-square matrix $A_a$ for each letter, and an output column $\mu$.
For $w=a_1\cdots a_d$ it gives $f(w)=\lambda A_w\mu$, where
$A_w=A_{a_1}\cdots A_{a_d}$ and $A_\eps=I_W$. Such series are called
\emph{recognizable}. A $W$-state Moore machine is a special case:
\begin{equation}\label{eq:moore-realization}
 A_a(q,q')=\one[\delta(q,a)=q'],\qquad f(w)=\lambda A_w c.
\end{equation}
Here $\lambda$ selects $q_0$. On a defined transition, multiplying by $A_a$ moves the single
$1$ in the row to the next state. Multiplying by $c$ reads its output.

\subsection{Noncommutative algebraic branching programs}

An \emph{algebraic branching program} (ABP) is a finite directed
acyclic graph with a source and a sink. Each edge has an affine-linear
label $c_0+\sum_{a\in\Sigma}c_a a$. Multiply the labels along each
source-to-sink path in their order, then add over paths. For example,
a diamond with upper route $x,y$ and lower route $-y,x$ computes
$xy-yx$. We count all vertices, including the source and sink, and
write $\ABP(p)$ for the minimum vertex count of an ABP computing $p$.

In a \emph{layered} graph, an edge goes from layer $i$ to layer $i+1$.
If there are $d$ steps from source to sink and every edge label is
homogeneous linear (zero constant term), every path contributes only
words of length $d$. A layered deterministic machine likewise reads
one letter per layer and takes its output at the last layer. The width
of a layer is its number of vertices, and the width of the graph is the
maximum over its layers. The general ABP theorem also
allows unlayered graphs and constant terms.

\subsection{Deterministic hierarchical state machines}\label{sec:model}

A binary DHSM describes an automaton by modules $C_1,\ldots,C_m$.
Module $C_i$ has ordinary nodes $N_i$, designated entries $I_i$ and
exits $O_i$ among them, and boxes $B_i$. A box $b$ calls a module
$C_{j(b)}$ of larger index. The root has a single start entry.
Expanding a box makes a separate copy of its callee. Two boxes that
call the same module may therefore continue at different nodes after
returning. We use the expansion semantics of~\cite{AY01,Alur03}.

An edge consumes one letter. It may enter a box at a \emph{call port}
$(b,u)$ for a callee entry $u$, or leave it from a \emph{return port}
$(b,e)$ for a callee exit $e$. These are distinct ports even if an entry
is also an exit. More precisely, the source of a local edge is an
ordinary node or a return port, and its target is an ordinary node or
a call port.

The \emph{expansion} of a module is an ordinary finite automaton.
Construct it from the largest module index downwards. Keep the module's
ordinary nodes and put a fresh copy of the expanded callee in each box.
In every local edge, replace a call-port target $(b,u)$ by entry $u$ in
box $b$'s copy, and a return-port source $(b,e)$ by exit $e$ in that
copy. Keep the letter on the edge and all edges inside each copy.
The expansion of the DHSM is the expansion of its root module, started
at the root entry. Each state can thus be named by the sequence of
enclosing boxes followed by its ordinary node.
Thus, an expanded state consists of at most $h-1$ enclosing box names and
one ordinary node. 
Each box name has at most $n$ choices. 
Summing over stack lengths and adding a sink gives at most $(n+2)^{h+2}$ states
for an expanded machine. 

Reaching an exit permits a return edge on the next letter;
the run may also continue inside the module. Determinism requires at
most one enabled edge per letter in the expansion. A word is accepted
if its run ends at an accepting ordinary node, even inside a box.
Modules may contain loops. 

For two descriptions, $n$ counts their explicit nodes, boxes, interface
lists, and edges together. The depth $h$ is the maximum number of
simultaneously active modules. Since calls increase the module index,
$h\le m$ for one description and $h\le n$ for the pair. The \emph{equivalence
problem} asks whether the two root entries accept the same language.

We can reduce the equivalence problem of two DHSMs to one Moore machine.
First, we complete each expanded machine by sending missing transitions to a
rejecting sink. A state of the product then records where both machines
are after the same word. Give it output
\begin{equation}\label{eq:signed}
  c(q_A,q_B)=\one[q_A\text{ accepts}]-\one[q_B\text{ accepts}].
\end{equation}
The product is a Moore machine. Its series is
$f=\chi_{L_A}-\chi_{L_B}$, so equivalence is exactly the condition
$f=0$.
From the bound on the number of states in an expanded machine, and assuming both machines have the same $n$ and $h$,
we have that the product has at most $W_0=(n+2)^{2(h+2)}$ states.

Conversely, any Moore machine with outputs in $\{-1,0,1\}$ gives
two languages by accepting its positive and negative states,
respectively, and rejecting on all zero states. 
Their characteristic series have the given difference.

\subsection{Some easy cases}\label{sec:moore-evidence}

For two inequivalent machines, let $d$ be the length of a shortest word
on which they disagree. The coefficient of such a word in the difference
$f_d$ is $1$ or $-1$. Any matrix substitution that detects $f_d$
detects the series degree by degree. For a single Moore machine, we can
likewise choose the first length at which some word has nonzero output.
We show two easy cases that are intuitive starting points for the Moore bound conjecture.

\smallskip
\noindent\textbf{Few shortest distinguishing words.}
Suppose there are $t$ such words. Then
$\nu(f)\le 1+\lfloor\log_2 t\rfloor$, by the isolating-position
argument of Arvind, Joglekar, Mukhopadhyay, and Raja~\cite{AJMR19}.
To see why, choose a position where the candidate words disagree.
Keep the smaller nonempty group, recording the letter it has at that
position. Repeat until one word remains. After $q\le\lfloor\log_2 t\rfloor$
choices, just one supported word matches all the recorded letters.

Sort the marked positions from left to right. Draw a path with vertices
$0,\ldots,q$, and label its $j$-th forward edge by the $j$-th marked
letter. At vertex $i$ give both letters a loop of weight $z_i$.
Give the forward edges weight one and use the weighted adjacency
matrix of each letter for its substitution. If the gaps around the
marks have lengths $e_0,\ldots,e_q$, the monomial
$z_0^{e_0}\cdots z_q^{e_q}$ in entry $(0,q)$ forces every forward
step to occur at its prescribed position. Its coefficient is
the coefficient of the isolated word. Thus if $t\le W^C$ for a fixed
$C$, the detecting dimension is logarithmic in $W$.
For $t=1$, scalars already suffice.

\smallskip
\noindent\textbf{A shortest word with few occurrences of one letter.}
Suppose some supported word of length $d$ contains exactly $r$
occurrences of $y$. Write it as $x^{e_0}yx^{e_1}\cdots yx^{e_r}$.
On vertices $0,\ldots,r$, let $y$ advance one step and let $x$ loop
at vertex $i$ with weight $z_i$. In entry $(0,r)$ a word must use
exactly $r$ forward steps, and the monomial $z_0^{e_0}\cdots z_r^{e_r}$
determines every intervening run. Only the chosen word contributes to
its coefficient. This gives $\nu(f)\le r+1$, whatever the length of
the runs or the number of other shortest distinguishing words.
For example, $r$ can count reset events separated by long stretches
of ordinary input.

\section[The Moore Bound Conjecture]{The Moore Bound Conjecture}\label{sec:moore-bound}

Recall that Conjecture~\ref{conj:moore} states that the PI index of a Moore machine is bounded above
by a polylogarithmic function of its number of states. 
In this section, we provide some evidence from easy cases, show that there is a logarithmic lower bound,
and connect the conjecture to the Bogdanov--Wee conjecture.

\subsection{Relation to ABPs and the Bogdanov--Wee conjecture}\label{sec:bw}

The ideal Bogdanov--Wee conjecture (\cref{conj:bw}) asks for ABP
size at least $2^{ck}$ for every nonzero identity of $M_k(\Q)$, for a
fixed $c>0$. In terms of detecting dimension, this is a logarithmic
bound in the ABP vertex count. We first give the transfer for any
bound on detecting dimension.

Only binary homogeneous polynomials are needed for the implication
below. We do not assume that \cref{conj:bw} holds uniformly in
positive characteristic.

The $O(\log W)$ bound is implicit in~\cite[Theorem~17, proof of
Lemma~25, and Claim~26]{ACGMR23}. For a nonzero $W$-dimensional
recognizable series, $\sum_{d<W}f_d$ is nonzero
by Sch\"utzenberger's short-word criterion \cite[Theorem~17]{ACGMR23}
and has an ABP
with $O(W^2)$ vertices. If $f\in\PI_k$, the truncation is an
identity, so Bogdanov--Wee gives $2^{ck}\leq O(W^2)$.
Their Claim~26 passes a matrix witness from the truncation to the
rational series by scaling. This argument allows arbitrary weights.

The next lemma instead keeps only the first nonzero component. It
preserves the original state bound, functional letter transitions,
and terminal signs. It is an existence argument.

\begin{lemma}[Shortest-component lemma]\label[lemma]{lem:geodesic}
Let $f\ne0$ be the series of a $W$-state Moore machine, and let
$D=\min\{|w|:f(w)\ne0\}$. Then $D\leq W-1$, and $p=f_D$ has a
homogeneous layered partial deterministic realization with at most $W$
states and the same allowed terminal outputs. In particular,
$\ABP(p)\leq W$ when $D\geq1$.
\end{lemma}
\begin{proof}
A shortest path to a nonzero-output state is simple, proving the length
bound. Give every reachable state its shortest-access distance. Keep
states of distance at most $D$, keep only edges increasing distance by
one, and keep the original outputs only at distance $D$.

Suppose $w=uv$, $|w|=D$, and $f(w)\ne0$. If the state reached by $u$
had a shorter access word $u'$, then $u'v$ would have the same nonzero
output and length less than $D$. Thus every prefix of $w$ follows a
retained edge. Conversely, each retained accepting path has length
$D$ and the correct coefficient. The resulting machine computes $f_D$.

To obtain an ABP, keep layers $0,\ldots,D-1$ and add a single sink.
The edge from a last-predecessor state $q$ to the sink is labeled
$\sum_{a\in\Sigma}c(\delta(q,a))a$, with undefined edges omitted.
Earlier edges retain their letter labels. This uses no more vertices
than the layered machine. The case $D=0$ is a nonzero constant and
needs no identity lower bound.
\end{proof}

\begin{remark}\label{rem:weighted-first-component}
For a linear representation $f(w)=\lambda A_w\mu$, put
$V_i=\operatorname{span}\{\lambda A_u:|u|\leq i\}$ and $V_{-1}=0$.
Right multiplication by $A_a$ induces a map
$V_i/V_{i-1}\longrightarrow V_{i+1}/V_i$.
If $V_i=V_{i-1}$, the space has stabilized: it contains all
subsequent rows. Each layer through the first nonzero degree $D$
therefore contributes at least one dimension, giving $D+1\le W$.
By minimality of $D$, $\mu$ annihilates $V_{D-1}$,
so these maps, the class of $\lambda$ in $V_0$, and the induced
terminal functional on $V_D/V_{D-1}$ realize $f_D$. Their total
dimension is $\dim V_D\leq W$. This construction generally introduces
arbitrary edge weights. The deterministic construction in
\cref{lem:geodesic} additionally preserves functional letter
transitions and the original terminal outputs, which is what keeps
the reduction within the signed Moore subclass.
\end{remark}

\begin{theorem}[Size-preserving transfer of detecting dimension]
\label{thm:abp-moore-transfer}
Fix a field of characteristic zero and a finite alphabet. Suppose
$F(s)\ge1$ bounds the detecting dimension of every nonzero homogeneous
polynomial computed by an ABP with at most $s$ vertices. Then every
nonzero series $f$ of a Moore machine with at most $W$ states satisfies
\[
              \nu(f)=\kappa(f)+1\le F(W).
\]
The same conclusion holds for weighted representations of dimension at
most $W$. In the deterministic case it suffices to assume the ABP bound
for the layered machines of \cref{lem:geodesic}.
\end{theorem}
\begin{proof}
Let $p$ be the first nonzero homogeneous component of $f$. A nonzero
constant is detected in dimension one. In positive degree,
\cref{lem:geodesic} realizes $p$ with at most $W$ vertices. In the
weighted case use the layers from \cref{rem:weighted-first-component}
and absorb the terminal output weights into edges to a single sink.
Thus $\nu(f)\le\nu(p)\le F(W)$, since detecting one component suffices.
\end{proof}

In particular the Moore bound function can be taken to be $G(W)=F(W)$.
If a Bogdanov--Wee type hypothesis is given as a size lower bound
$L(k)$ for every nonzero identity of $M_k$, take
\[
              F(s)=\min\{k\ge1:L(k)>s\}
\]
whenever the set is nonempty. An ABP with at most $s$ vertices cannot
compute a nonzero identity at that order. The strict inequality matters
because an ABP with exactly $L(k)$ vertices is allowed.

\begin{corollary}[Ideal Bogdanov--Wee implies the logarithmic Moore bound]
\label[corollary]{prop:moore}
Under \cref{conj:bw}, every nonzero rational-output binary Moore series
on $W$ states satisfies $\kappa(f)\le c^{-1}\log_2 W$.
Consequently the ideal Moore Bound Conjecture (\cref{conj:moore}) holds
with exponent $r=1$.
\end{corollary}
\begin{proof}
Ideal Bogdanov--Wee gives $L(k)=2^{ck}$. At
$k=1+\lfloor c^{-1}\log_2 W\rfloor$ we have $L(k)>W$.
Apply \cref{thm:abp-moore-transfer} and subtract one for the PI-index.
\end{proof}

The \emph{logarithmic Moore conjecture} asks for
$\nu(f)=O(\log(W+1))$. The Moore Bound Conjecture allows any fixed
power of $\log(W+1)$. The logarithmic version would be tight
in order of growth by \cref{prop:alternant-family}. The polylogarithmic
version already gives randomized polynomial time for DHSM equivalence.

\begin{remark}[The formula formulation also implies the Moore bound]
\label[remark]{rem:formula}
Suppose instead that every nonzero identity of $M_k(\Q)$ requires
noncommutative \emph{formula} size at least $2^{c k}$, for a fixed $c>0$.
A layered ABP of width at most $W$ and depth $D\leq W$ can be converted
to a formula of size
\[
 W^{O(\log(D+1))}=2^{O(\log^2(W+1))}.
\]
Indeed, split a source-to-sink path at a middle layer and sum, over its
at most $W$ vertices, the product of the corresponding prefix and
suffix polynomials---this is the usual divide-and-conquer formula
for an iterated matrix product.
Recursive splitting gives the size recurrence
$T(D)\leq 2W T(\lceil D/2\rceil)+O(W)$, with a constant-size
base case over our binary alphabet. Applying this to the ABP of
\cref{lem:geodesic} bounds the PI-index by $O(\log^2(W+1))$.
Consequently the formula formulation of Bogdanov--Wee implies
\cref{conj:moore} with $r=2$.
\end{remark}

\subsection[A family with a logarithmic lower bound]{A family with a logarithmic lower bound}\label{sec:moore-lower}

We now show that the logarithmic form of the Moore bound conjecture would be optimal up to the constant factor:
some $W$-state Moore machines require matrices of order $\Omega(\log W)$
to detect their output series, even with binary input and outputs in
$\{-1,0,1\}$. 
By \cref{thm:abp-moore-transfer}, this also rules out a
universal $o(\log n)$ detecting bound for ABPs on at most $n$ vertices.

The following Cayley--Hamilton alternants give an explicit family
with unbounded PI-index. They are the Vandermonde case of Bergman's
classical characterization~\cite{Bergman79}. We give the identity proof
and its deterministic realization explicitly here. The algebraic identities
are classical; the point here is the state count and the preservation
of a binary alphabet and signed deterministic outputs. Related
exponential ABP lower bounds for algebraicity identities already
appear in~\cite[Lemma~6.4]{BW05}.

\begin{proposition}[A binary family of logarithmic index]
\label[proposition]{prop:alternant-family}
For every $k\geq1$, there is a complete binary Moore machine
$\mathcal A_k$, with outputs in $\{-1,0,1\}$, whose series $p_k$ is
a homogeneous polynomial and satisfies
\[
 \kappa(p_k)=k,\qquad
 W_k\leq 1+2(k+1)(2^{k+1}-1)<(k+1)2^{k+2}.
\]
Deleting its zero-output sink leaves an acyclic transition graph.
The polynomial is explicitly
\begin{equation}\label{eq:alternant-family}
 p_k(x,y)=\sum_{\sigma\in S_{k+1}}\operatorname{sgn}(\sigma)\,
 y^{\sigma(0)}x y^{\sigma(1)}x\cdots x y^{\sigma(k)},
\end{equation}
where $S_{k+1}$ permutes $\{0,\ldots,k\}$. Its degree is
$d_k=k(k+3)/2$.
\end{proposition}
\begin{proof}
For fixed $X\in M_k$, the expression in \eqref{eq:alternant-family}
is alternating and multilinear in the $k+1$ slots filled by
$I,Y,\ldots,Y^k$. These matrices are linearly dependent by the
Cayley--Hamilton theorem, so $p_k(X,Y)=0$ and $p_k\in\PI_k$.

For a witness in dimension $k+1$, set
\[
 Y=\diag(1,2,\ldots,k+1),\qquad
 X=\sum_{i=1}^k E_{i,i+1},
\]
where $E_{i,j}$ is the matrix unit with its single nonzero entry at
$(i,j)$. Each occurrence of $X$ advances one position along the
chain. Consequently,
\[
 \bigl(p_k(X,Y)\bigr)_{1,k+1}
 =\det\bigl(i^{j-1}\bigr)_{1\leq i,j\leq k+1}
 =\prod_{1\leq i<j\leq k+1}(j-i)\ne0.
\]
Thus $p_k\notin\PI_{k+1}$, proving that its index is exactly $k$.
Distinct permutations in \eqref{eq:alternant-family} give distinct
words: the $k$ occurrences of $x$ uniquely delimit the $k+1$
possibly empty blocks of $y$'s. Hence its coefficients are signed.

We now construct $\mathcal A_k$. Apart from a zero-output sink,
its states are triples $(U,\eta,t)$, where
$U\subsetneq\{0,\ldots,k\}$ records completed block lengths,
$\eta\in\{1,-1\}$ records their permutation sign, and
$0\leq t\leq k$ is the current block length. The initial state is
$(\varnothing,1,0)$. Reading $y$ increments $t$, with overflow sent
to the sink. Reading $x$ is allowed when $|U|<k$ and $t\notin U$;
it sends the state to
\[
 \left(U\cup\{t\},\,
       \eta(-1)^{|\{u\in U:u>t\}|},\,0\right).
\]
All other $x$-transitions go to the sink, which loops on both letters.
The output of $(U,\eta,t)$ is zero unless $|U|=k$ and $t$ is the
sole element outside $U$. In that case the output is
\[
 \eta(-1)^{|\{u\in U:u>t\}|}.
\]
The sign updates count exactly the inversions introduced by each
new block length, including the final block. Thus the nonzero-output
words are precisely the words in \eqref{eq:alternant-family}, with
the required coefficients. All have length $d_k$.

There are $2^{k+1}-1$ choices of $U$, two choices of $\eta$, and
$k+1$ choices of $t$, plus the sink. Removing unreachable states
gives the asserted bound. On every transition outside the sink,
the integer
\[
 |U|+\sum_{u\in U}u+t
\]
increases by exactly one. The remaining graph is therefore acyclic.
\end{proof}

These machines already give a difference of two finite languages:
accept their positive-output states for one language and their
negative-output states for the other. Moreover, every proper subset
$U$ occurs in a reachable state $(U,1,0)$: read its elements in
increasing order as block lengths, each followed by $x$. Together with the reachable
sink, this gives $W_k\geq2^{k+1}$. Hence the displayed construction
satisfies
\[
 \kappa(p_k)=\log_2 W_k-O(\log\log W_k).
\]
In particular, a universal bound
$\kappa(f)\leq c\log_2 W+O(1)$ would require $c\geq1$.
The conjectured logarithmic scale is therefore necessary even for
binary deterministic signed-output machines with finite support.

\section{A Randomized Algorithm for DHSM Equivalence}\label{sec:algo}

In this section, we provide a randomized algorithm for checking
equivalence on two DHSMs by evaluating their characteristic series on
the same pair of (randomly chosen) matrices. 
An evaluation with different values certifies that the languages differ. 
This requires that the matrix order is sufficiently large.
Given a sufficient matrix order
$k$, we show how to find such a difference with probability at least
$3/4$ in time polynomial in $k$ and the input size. 
The overall complexity depends on a bound on $k$:
with the Moore bound conjecture, we get a $\mathsf{coRP}$ algorithm;
with a $2^{O((\log\log W)^2)}$ bound in the number $W$ of states of the expanded product machine, we get a randomized quasi-polynomial algorithm.

\subsection{Evaluating the hierarchy without expansion}\label{sec:evaluation}

A first obstacle is to avoid ``blowing up'' a DHSM to get a Moore machine: the Moore
machine can be exponentially big.
If two boxes call the same module, its expansion contains two
copies, but the words taking an entry to an exit are the same in both. 
Alur and Yannakakis exploit this sharing for reachability by
recording which exits an entry can reach~\mbox{\cite[Fig.~3]{AY01}}.
For language equivalence we also need the words read along those
paths. We summarize them by a series for each entry and exit, and
use a second series for words accepted during the call. Each caller
reuses these summaries and supplies its own transitions after return.
In this way, we construct a set of formal polynomial equations 
in time polynomial in the DHSMs.

Fix a matrix order $k$. We first compute the two root summaries at this
order and then determine which choices of $k$ suffice. Write $\mathcal E_i$ for the finite expansion of module
$C_i$, considered in isolation. For an entry $u$ and an exit $e$ define
\begin{align*}
 F_i[u,e]=\sum_{w:\,u\xrightarrow{w}_{\mathcal E_i}e}w\quad & \mbox{ and } & \quad
 G_i[u]=\sum_{w:\,u\xrightarrow{w}_{\mathcal E_i}q,\ q\text{ accepting}}w.
\end{align*}
Paths must stay within this invocation of $C_i$. The second series
includes endpoints inside its descendant boxes. The first includes
\emph{all} such paths ending at $e$, including those that visited exits
earlier and continued internally. Paths may have length zero. Because
the expansion is deterministic, these are characteristic series.

Process modules in reverse call order. For a fixed $C_i$, use the finite
set of local positions
\[
 V_i=N_i\ \dot\cup\ \{(b,u):b\in B_i,\ u\in I_{j(b)}\}.
\]
There are polynomially many such positions. Introduce a matrix $P_i$ of
series indexed by $V_i$. For an ordinary node $q$, set
\begin{equation}\label{eq:node-row}
 P_i[q,t]=\sum_{(q,a,t)\in E_i}a.
\end{equation}
For a call port $q=(b,u)$ with callee $C_j$, set
\begin{equation}\label{eq:call-row}
 P_i[(b,u),t]
   =\sum_{e\in O_j} F_j[u,e]
                   \sum_{((b,e),a,t)\in E_i}a.
\end{equation}
Products have the displayed order: first the word inside the callee,
then the letter on the return edge. Every entry of $P_i$ is proper,
even if some $F_j[u,e]$ has a nonzero constant term.

For each $e\in O_i$, let $b^e$ be the column that is $1$ at ordinary
node $e$ and $0$ elsewhere. Define another column $b^{\rm acc}$ by
\begin{equation}\label{eq:accept-rhs}
 b^{\rm acc}[q]=
 \begin{cases}
  \one[q\text{ accepting}],&q\in N_i,\\
  G_j[u],&q=(b,u),\ j=j(b).
 \end{cases}
\end{equation}
Solve the formal linear systems
\begin{equation}\label{eq:solve}
 U^e=b^e+P_iU^e,\qquad
 U^{\rm acc}=b^{\rm acc}+P_iU^{\rm acc}.
\end{equation}
The desired summaries are $F_i[u,e]=U^e[u]$ and
$G_i[u]=U^{\rm acc}[u]$ for $u\in I_i$. The root characteristic series
is $G_1[u_0]$.

\begin{lemma}[Correctness and properness of summaries]\label[lemma]{lem:summaries}
Equations \eqref{eq:node-row}--\eqref{eq:solve} compute the specified
series. They have unique formal solutions
$U=(I-P_i)^{-1}b$, and every matrix inverted is the identity at
$x=y=0$.
\end{lemma}
\begin{proof}
For an ordinary node, a path either stops there or takes one local
labeled edge. For a call port $(b,u)$, a path either ends in the callee,
which contributes $G_j[u]$ in the acceptance equation, or eventually
takes its first edge leaving this invocation of box $b$. That edge has
a unique source $(b,e)$ and a label $a$. The preceding subpath stays
inside the callee and ends at $e$, contributing $F_j[u,e]$; the rest
starts at the edge's target. This is a unique decomposition of paths.
Earlier visits to an exit are included in the preceding subpath, not
mistakenly treated as returns. No accepting endpoint is counted both
inside a callee and after a return edge.

All terms in a transition row have a letter factor, so $P_i(0)=0$.
Consequently $\sum_{r\geq0}P_i^r$ is a well-defined formal inverse of
$I-P_i$. Uniqueness follows degree by degree. Induction over modules
proves the semantic claims.
\end{proof}

\begin{example}
Let a callee consist of one accepting node $u$, which is both entry
and exit, with an $x$-loop. Its two summaries are
$F[u,u]=G[u]=(1-x)^{-1}$. A caller reads $y$ to enter this box and
can read another $y$ from its return port to a terminal accepting
node. Its language is $\{yx^j:j\geq0\}\cup\{yx^jy:j\geq0\}$,
and its root summary is $y(1-x)^{-1}(1+y)$. The constant term in
$F[u,u]$, repeated visits to the exit, and acceptance before returning
are all necessary here. The call-row transition is $(1-x)^{-1}y$,
which is proper despite the constant term in $F[u,u]$.
\end{example}

Even the one-node loop above represents infinitely many words.
For the algorithm we need a finite calculation on the entries of the
two test matrices. 
The next lemma builds a circuit that shares each
callee's computed values among its callers and keeps track of the
divisions that must be defined when we evaluate it.

\begin{lemma}[Succinct matrix evaluation]\label[lemma]{lem:eval}
For any integer $k\geq1$, the generic $k\times k$ evaluations of the
two root series, and their difference, are computed by a commutative
rational circuit of size $S=\poly(n,k)$ in the $2k^2$ matrix entries.
The circuit uses integer constants $0,1,-1$, is defined at the origin,
and every scalar reciprocal introduced can be chosen to have operand
value $1$ at the origin. At numerical inputs where the circuit is
defined it can be evaluated in $\poly(n,k)$ field operations.
\end{lemma}
\begin{proof}
Replace each series in \eqref{eq:solve} by its $k\times k$ matrix
evaluation. The matrix $I-P_i$ becomes an ordinary block matrix of
dimension $k|V_i|$. Invert it and apply it to the block columns for
all exits and acceptance. Each callee summary is computed once and
shared by its callers. Both the number of systems and their dimensions
are polynomial in $n$ and $k$.

To obtain a scalar circuit with a controlled domain, express each block
inverse by its adjugate divided by its determinant. Determinants and
adjugates have uniform polynomial-size division-free circuits over the
integers~\cite{Berkowitz84}. These circuits do not 
introduce any further denominators. Since each block matrix equals the identity
at the origin, every determinant being reciprocated has value $1$
there. Sharing is preserved throughout. Formal correctness follows
from \cref{lem:summaries}; the same circuit defines the associated
commutative rational functions.
\end{proof}

The dimension bound guarantees that some word length $d$ can
reveal a difference, while the circuit combines all lengths in one
output. To see why that difference survives, multiply both input
matrices by a formal variable $t$. Every word of length $d$ then
carries the factor $t^d$, so contributions from other lengths cannot
cancel its degree-$d$ coefficient.
The next lemma shows that the circuit computes a nonzero
rational function in at least one entry exactly when matrices of
order $k$ detect the difference series.

\begin{lemma}[From homogeneous detection to rational detection]
\label[lemma]{lem:rational-nonzero}
For $f=\chi_{L_A}-\chi_{L_B}$, the output matrix of
\cref{lem:eval} is a nonzero matrix of rational functions if and only
if $f\notin\PI_k$.
\end{lemma}
\begin{proof}
The circuit is regular at the origin. Substitute $tX,tY$ for its
generic matrix inputs and expand at $t=0$. The result is
\eqref{eq:scaling} by the formal summary equations. If some component
$f_d(X,Y)$ is nonzero, this formal series, and hence the rational
function, is nonzero. Conversely, if all components are zero, the
formal expansion is zero. A rational function with a denominator
nonzero at the origin injects into the formal power-series ring, so
the rational function itself is zero.
\end{proof}

\subsection{The randomized algorithm and its bit complexity}

There is an additional issue: a witness that works in characteristic zero can disappear when
we compute reductions modulo a prime.
Also, the rational functions in \cref{lem:eval} can have exponential
degree despite their polynomial circuit size. Both issues are addressed
by the following elementary fingerprint lemma. 
Ibarra and Moran gave a randomized polynomial-time equivalence
test for arithmetic straight-line programs over the rationals using
modular evaluation~\mbox{\cite{IbarraMoran83}}. We specialize this
idea to our circuit. After choosing a prime, we apply the
Schwartz--Zippel bound~\cite{Schwartz80,Zippel79} to a product
that checks both a nonzero output numerator and the validity of every
division. The proof in \cref{app:sampling} gives the bit cost
and one-sided error bound for this version.
In the following, a singular evaluation is
always treated as acceptance, preserving the one-sided error guarantee.

\begin{lemma}[Rational-circuit fingerprinting]\label[lemma]{lem:fingerprint}
Let $\mathcal C$ be a scalar or vector rational circuit of size $S$,
with constants $0,1,-1$, defined at the origin, and with every reciprocal
operand equal to $1$ there. In randomized time $\poly(S)$ one can
evaluate $\mathcal C$ modulo a prime of $O(S)$ bits so that:
\begin{enumerate}[(i)]
 \item if the output is zero over $\Q$, no defined evaluation is nonzero;
 \item if the output is nonzero over $\Q$, the evaluation is defined
       and nonzero with probability at least $3/4$.
\end{enumerate}
Failures of prime generation or bounded sampling are counted as
unsuccessful evaluations in (ii). No coefficient expansion is required.
\end{lemma}
The proof in \cref{app:sampling} controls two ways of missing a
difference. A prime can erase every coefficient of a nonzero numerator.
Even at a good prime a sampled entry can be a root of that numerator
or of a denominator. We apply the Schwartz--Zippel lemma 
to their product to control both events at once.
Bounding these events lets us use shared arithmetic
circuits without ever listing their coefficients.

\begin{theorem}[DHSM equivalence from any Moore dimension bound]
\label{thm:main}
Suppose $G(W)\ge1$ bounds the detecting dimension of every nonzero
signed-output binary Moore series on at most $W$ states. For a pair of
binary DHSMs of total size $n$ and depth at most $h$, set
$W_0=(n+2)^{2(h+2)}$. Given any integer $k\ge G(W_0)$, equivalence
can be tested in $\poly(n,k)$ bit operations. The test always accepts
equivalent inputs and rejects inequivalent ones with probability at
least $3/4$.

If a procedure computes such a $k$ from $n,h$ in $t(n,h)$ bit
operations, the resulting uniform algorithm uses
$t(n,h)+\poly(n,k)$ bit operations. In particular, whenever $G$ is
integer valued and computable, one may take $k=G(W_0)$ and include
its computation in $t$.
\end{theorem}
\begin{proof}
Use \cref{lem:eval} to build the shared rational circuit for the
difference of the root summaries at order $k$. Evaluate it at the
random prime and matrices of \cref{lem:fingerprint}. Reject exactly
when the evaluation is defined and has a nonzero output entry.

Equal languages have zero difference, so the test always accepts.
For unequal languages the signed product has at most $W_0 = (n+2)^{2(h+2)}$ states by expansion.
Its difference series is detected at order at most
$G(W_0)$ and hence at order $k$ by padding. The circuit is nonzero by
\cref{lem:rational-nonzero}. The fingerprint lemma now gives the stated
rejection probability and bit cost. The integer $W_0$ has
$O((h+2)\log(n+2))$ bits and can itself be computed in polynomial time.
One may use $h=n$ when the depth is unknown. For a restricted class of
input pairs, the same proof only needs $k$ to detect nonzero difference
series within that class.
\end{proof}

We obtain the following consequences for polynomial and quasipolynomial running times.
\begin{enumerate}[(i)]
\item If $G(W)=O((\log(W+2))^r)$ for a fixed $r\ge1$, binary DHSM
equivalence is in $\coRP$. In particular this holds for a logarithmic
bound ($r=1$).
\item If $G(W)\le 2^{O((1+\log\log(W+2))^2)}$, binary DHSM equivalence
is in $\mathsf{coRQP}$, with bit time $2^{O((\log(n+2))^2)}$.
\end{enumerate}
Here $\coRP$ (resp.\ $\mathsf{coRQP}$) denotes one-sided randomized polynomial (resp.\ quasipolynomial) time,
with certain acceptance on equal languages.
In both cases use an explicit upper estimate for $G$ in \cref{thm:main}.
Let $b=\lceil\log_2(W_0+2)\rceil$, computed by
integer comparisons. In (i) choose $k=C b^{\lceil r\rceil}$ for a fixed
integer $C$ large enough to cover the bound. For integer $r$ this has
order $O(((h+2)\log(n+2))^r)$, polynomial in $n$ since $h\le n$.
In (ii) choose $k=2^{C(1+\lceil\log_2 b\rceil)^2}$. Since
$b=O(n\log(n+2))$, writing $k$ in binary takes polynomial time and
$\poly(n,k)=2^{O((\log(n+2))^2)}$. 

\begin{corollary}[Consequence of Bogdanov--Wee]\label[corollary]{cor:bw-dha}
The characteristic-zero ABP formulation of Bogdanov--Wee implies
binary DHSM equivalence is in $\coRP$, with detecting dimension
$O((h+2)\log(n+2))$. 
Its formula formulation also implies membership
in $\coRP$, with dimension $O(((h+2)\log(n+2))^2)$.
\end{corollary}

\begin{remark}[Roles of the expanded and succinct descriptions]
The expanded Moore machine is used only to invoke the conjectured index
bound. When this bound is obtained from Bogdanov--Wee, the associated
ABP likewise serves only in the existence argument of \cref{thm:abp-moore-transfer}.
Numerical evaluation uses the separate polynomial-size hierarchical
circuit. Thus the running time depends on the succinct description and
the detecting dimension, rather than the expanded state count.
\end{remark}

\section{The main result: a bound for ABPs}
\label{sec:abp-bound}

We now state our main result, a general bound for ABPs.
Throughout, $s$ counts the vertices of the ABP, including its source and sink, 
$W$ counts the states of a
Moore machine or the dimension of a linear representation, and $n$ is
the succinct size of a pair of DHSMs.

\begin{theorem}[Detecting a polynomial computed by an ABP]\label{thm:jump-abp}
Let an $s$-vertex noncommutative ABP over a field $K$ of characteristic
zero compute a nonzero polynomial $f$. Its graph may be any finite
directed acyclic graph, with affine-linear edge labels in any finite
alphabet. There is a substitution of $k$-square matrices over $K$ for
the letters at which $f$ is nonzero, with
\[
                  k\le 2^{O((1+\log\log(s+2))^2)}.
\]
\end{theorem}

We will prove the theorem in 
\cref{sec:recursive-jumps}, after an informal overview in \cref{sec:degree-square}.
But first, we summarize the following immediate conclusions.

First, read contrapositively, \cref{thm:jump-abp} is a lower bound on the
size of ABPs for matrix identities. The Amitsur--Levitzki theorem
gives only a bound linear in $k$: an ABP on $s$ vertices computes a
polynomial of degree at most $s-1$, so an identity of $M_k(K)$ needs
$s\ge2k+1$.

\begin{corollary}[ABP size of matrix identities]
\label[corollary]{cor:abp-identity-size}
There is an absolute constant $c>0$ with the following property. For
every field $K$ of characteristic zero, every finite alphabet and every
$k\ge1$, an ABP computing a nonzero polynomial identity of $M_k(K)$
has at least $2^{2^{c\sqrt{\log_2 k}}}$ vertices.
\end{corollary}
\begin{proof}
Let $C\ge1$ be the constant of \cref{thm:jump-abp}: a nonzero
polynomial computed by an $s$-vertex ABP is nonzero at some
substitution of matrices of order $\nu\le2^{C(1+\log_2\log_2(s+2))^2}$,
and by padding with zeros also at every larger order. Put
$c=1/(4\sqrt C)$ and suppose an $s$-vertex ABP computes a nonzero
identity of $M_k(K)$. Then $s\ge2k+1\ge3$ as noted above.
For $k=1$ the claimed bound is $2^{2^0}=2<s$, so let $k\ge2$; then $s\ge5$.

If $\log_2 k<16C$, then $c\sqrt{\log_2k}<1$ and
$2^{2^{c\sqrt{\log_2 k}}}<4<s$.
Otherwise $k<\nu$ gives $\log_2 k<C(1+\log_2\log_2(s+2))^2$, so
\[
 \log_2\log_2(s+2)>\sqrt{\log_2 k/C}-1\ge y,
 \qquad y=\tfrac12\sqrt{\log_2 k/C}\ge2 .
\]
Hence $s>2^{2^y}-2\ge2^{2^y-1}\ge2^{2^{y/2}}$, and
$y/2=c\sqrt{\log_2 k}$.
\end{proof}

Second, every nonzero series $f$ of a $W$-state Moore machine over a field of
characteristic zero satisfies
\[
                 \kappa(f)+1\le 2^{O((1+\log\log(W+2))^2)} .
\]
The same estimate holds for a weighted linear representation of dimension $W$.
This follows by using the detecting dimension from \cref{thm:jump-abp} as $F$ in
\cref{thm:abp-moore-transfer}. The transfer replaces the ABP vertex
budget by $W$ with no loss in the dimension bound.

Third, DHSM equivalence can be solved in randomized quasi-polynomial time with one-sided error.

\begin{corollary}[Randomized quasipolynomial DHSM equivalence]\label[corollary]{cor:jump-time}
Binary DHSM equivalence for total description size $n$ has a one-sided
randomized algorithm using $2^{O((\log(n+2))^2)}$ bit operations. It
always accepts equivalent inputs and rejects inequivalent inputs with
probability at least $3/4$.
\end{corollary}
For an explicit dimension without
an unspecified constant, take $T=W_0^4$ and let $P$ be the least
power of two at least $1+3\lceil\log_2 T\rceil$. Start at $D=k=P$.
While $D<W_0$, replace $(D,k)$ by $(D^2,Pk)$. At exit,
\eqref{eq:jump-induction} guarantees a sufficient order $k$, since
the first nonzero component has degree below $W_0$. Use this $k$ in
\cref{thm:main}. There are $O(\log\log W_0)$ rounds, each multiplying
$k$ by $P=O(\log W_0)$, as required.

\section{Proof of Theorem~\ref{thm:jump-abp}: Informal Overview}\label{sec:degree-square}

We give an informal overview of the proof and the main ideas.
The proof uses divide-and-conquer twice inside a single matrix
evaluation. 
We cut a long word into short pieces and test what happens
inside them. 
We also test the order of the letters that join the pieces.
The second computation runs between the steps of the first. 
The saving comes from letting both computations use the same matrix coordinates.

Our goal is to answer the following question:
if a machine with $W$ states describes a nonzero polynomial, 
how large must the matrices be to detect it?
The conjecture is that it is $(\log W)^{O(1)}$, but we can only prove $(\log W)^{O(\log \log W)}$.

\paragraph*{What does a machine remember?}
Suppose a polynomial contains a word of length 100.
We could detect its coefficient by building matrices representing a path with 101 vertices:
\[
\begin{tikzpicture}[baseline=-.5ex,>=stealth]
  \foreach \i/\name in {0/0,1/1,2/2,3/3,5/99,6/100}
    \node (v\i) at (1.05*\i,0) {$\name$};
  \node (dots) at (4.2,0) {$\cdots$};
  \foreach \i/\j/\letter in {0/1/a,1/2/b,2/3/a,5/6/b}
    \draw[->] (v\i) -- node[above] {$\letter$} (v\j);
\end{tikzpicture}
\]
Give each letter a matrix with a $1$ on its edges and zeros elsewhere.
A matrix product counts paths with the prescribed labels. 
This lets us isolate any particular word.
So a polynomial of degree $d$ can always be detected using matrices of size $d+1$.

For a machine with $W$ states, its shortest nonzero word has length less than $W$. 
This gives the elementary bound $\nu(f)\le W$.
Recall that $\nu(f)$ is the least detecting matrix order. 
Equivalently, the greatest order at which every substitution vanishes is
$\kappa(f)=\nu(f)-1\le W-1$, with index zero when scalars detect $f$.

But a machine has much more structure than an arbitrary polynomial of degree $W$.
Imagine cutting a word into two pieces:
\[
\begin{tikzpicture}[baseline=-.5ex,>=stealth]
  \node (start) at (0,0) {start};
  \node[draw,circle,inner sep=2pt] (q) at (2.7,0) {$q$};
  \node (end) at (5.4,0) {output};
  \draw[->] (start) -- node[above] {prefix $u$} (q);
  \draw[->] (q) -- node[above] {suffix $v$} (end);
  \node[below=2pt] at (q.south) {\small state at the cut};
\end{tikzpicture}
\]
Everything the machine needs to remember about the prefix is contained in its current state.
There are only $W$ possible states.
Thus, the matrix whose entries are
$
M[u,v]=f[uv]
$
has rank at most $W$. Here $f[uv]$ means the coefficient of the word formed by joining $u$ and $v$.

We will keep exploiting this limited ability to remember information. 
In an ABP, several paths may read the same prefix. At the cut,
we keep a row of numbers, one total weight for each vertex. To get
the coefficient of $uv$, multiply each prefix weight by the weight of
finishing on $v$ from that vertex, then add. This is the factorization
of the prefix table used in \mbox{\cref{sec:cut-ranks}}. From now on,
$s$ counts the vertices of the original ABP.

\paragraph*{Two short tasks inside one long word.}
We build the test by induction on the range of degrees it can handle.
The path test starts us off for small degrees. In each round we use a test
we already have to build one for longer words.
Fix an integer $D\ge2$. 
Suppose our test detects every nonzero polynomial of degree below
$D$ within our current size budget, using $B$ by $B$ matrices. 
Can we now detect a polynomial of degree below $D^2$?

Take the longest word in this range, of length $D^2-1$, and mark the
letters in positions $D,2D,\ldots,(D-1)D$. Below, each box contains
unmarked letters and each arrow reads one marked letter.
\[
\begin{tikzpicture}[baseline=-.5ex,>=stealth,
 piece/.style={draw,rounded corners,inner sep=4pt,font=\small}]
  \node[piece] (first) at (0,0) {$D-1$ letters};
  \node[piece] (second) at (3.2,0) {$D-1$ letters};
  \node (mid) at (5.2,0) {$\cdots$};
  \node[piece] (last) at (7.5,0) {$D-1$ letters};
  \draw[->] (first) -- node[above] {$a_1$} (second);
  \draw (second) -- (mid);
  \draw[->] (mid) -- node[above] {$a_{D-1}$} (last);
\end{tikzpicture}
\]
There are $D$ pieces and $D-1$ marks. For any shorter word the same
rule gives at most $D$ pieces, each shorter than $D$, and fewer than
$D$ marks. Thus both tasks fit the smaller degree range: test the
letters within each piece, then test the word formed by the marks.
The second word has one letter per mark, regardless of how long the
original pieces were.

Give each piece its own block of $B$ coordinates for a moment. Unmarked
letters act inside the current block. A mark moves to the next block;
call it a \emph{jump}. This takes as many as $DB$ coordinates. 
For instance, going from degree below $256$ to degree below $256^2$
could already require $256$ separate blocks. At the next round the
multiplier would be $256^2$. Starting at degree below two, the
multipliers through degree below $256$ would be $2\cdot4\cdot16=128$.
In general their product is half the final degree limit. 
We would have gained only a constant factor over the path test.
To use fewer coordinates, we must answer two questions. Which pieces can share a block
without losing the nonzero answer? Once we return to a block, how do
we tell which jump should come next?

\paragraph*{How do we know that anything survives the cut?}
For a small example, take $D=3$ and a word of length eight with
nonzero coefficient. Suppose it splits as
\[
        \underbrace{ab}_{\text{piece}}\quad
        \boxed{a}\quad
        \underbrace{ba}_{\text{piece}}\quad
        \boxed{b}\quad
        \underbrace{aa}_{\text{piece}} .
\]
Start by fixing the two marked letters and the last two pieces.
Let the first piece vary. Its coefficients form a polynomial of
degree two, and we know its $ab$ coefficient is nonzero. The test
for degrees below three therefore finds a nonzero matrix entry.
Keep one nonzero monomial coefficient in that entry. Now let the
second piece vary. Its polynomial is still nonzero: the choice $ba$
with final piece $aa$ witnesses exactly the coefficient we just kept.
Repeating this step tests all three pieces.

Eventually the matrix test will sum over \emph{all} placements of
the two jumps. Could a placement with different piece lengths cancel
what we found? Give the three pieces separate matrix variables for now.
The terms we kept have degree two in each of the three lists.
A placement with lengths $1,3,2$, for example, has different degrees
and cannot cancel them. This is the first use of the induction
in \cref{sec:recursive-jumps}. We can now ask how many of those lists
really need to stay separate.

\paragraph*{Sharing samples.}
Call the list of parameters for the letter matrices in a block a
\emph{sample}. Initially each piece has an independent sample. This
lets us test the pieces one at a time: after retaining a nonzero
coefficient for one, we still have fresh variables for the next.
Some of these samples can agree. For instance,
\[
  H(r_1,r_2,r_3,r_4)=(r_1-r_2)(r_3-r_4)
\]
vanishes if all four inputs agree, but $H(1,2,1,2)=1$. Two samples
serve four positions. At the other extreme,
$\prod_{i<j}(r_i-r_j)$ vanishes as soon as any two positions agree.

Why should a small machine have trouble producing the second
example? Cut the input in half. If a value from the first half turns
up again in the second, the product must vanish. Which values we saw
in the first half can therefore matter long after we saw them.

What rules out too many incompatible samples in our test? Make a
coefficient table at each cut between pieces, as we did for words.
Let $R$ be the sum of their ranks, including the cut before the first
piece. Think of $R$ as the work still to be done. When we give several
positions the same fresh sample, we can cross those positions off.
Even a failed attempt to share can help: if choices on the two sides
of a cut would cancel together, the surviving rows on one side must
fit in a space killed by the other. The proof of
\cref{lem:shared-lists} uses this observation to find a choice that
keeps the answer nonzero and leaves at most $3R/4$ of the work.
Each fresh sample thus removes a fixed fraction of what remains.
To force many distinct samples, the sum of the cut ranks would have
to grow exponentially in their number.
Repeating uses only $O(1+\log R)$ samples. In our recursion $R$ stays
polynomial in the original ABP size $s$, so $p=O(\log s)$ blocks
suffice for large $s$. We apply this argument to the particular
coefficient described next.

\paragraph*{Freeing the coordinates inside a block.}
Sharing samples saves blocks. Inside each block we still have two
jobs for the same $B$ coordinates. A piece can change the coordinate
on which the next jump will act. How can we keep its contribution
while giving the jumps all $B$ coordinates to work with?

Start with ordinary numbers. The coefficient of $t^3$ in
$7t^3+5t^4+2t^6$ already tells us the polynomial is nonzero.
Can we find a coefficient that is just as easy to use when the
polynomial takes matrix values?
Consider a matrix polynomial beginning $t^3(7I)+t^4C$. At its first
nonzero power of $t$, multiplication by an arbitrary matrix $U$
gives $7U$. The matrix $C$ can change coordinates at higher powers,
but it cannot affect this coefficient. We want the joint test on the
pieces to have exactly this property, even when the polynomial we are
testing vanishes on ordinary numbers.

Temporarily reduce the coefficients modulo two, keeping the matrix
entries as formal variables. Modulo two, we have $-1=1$. Put
\[
 L=\begin{pmatrix}0&0\\1&0\end{pmatrix},\qquad
 \partial=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
Then $\partial L-L\partial=\diag(1,-1)=I$. For $X=\xi I+tL$ and $Y=\eta I+t\partial$, with commuting scalar variables $\xi,\eta$,
the constant and linear terms cancel in $YX-XY$, leaving $t^2I$.
The commutator has survived, and its first nonzero coefficient
preserves both coordinates.
This is the unusual step. The order of multiplication produced
a nonzero answer, yet the coefficient we keep acts like an ordinary
number on every coordinate.

For example, suppose a jump is meant to send coordinate $1$ to
coordinate $2$. Its matrix is $E_{12}$, which has a single one
in row $1$, column $2$. An ordinary matrix $C$ inserted just
before the jump can change which coordinate reaches it.
A scalar matrix gives $(cI)E_{12}=cE_{12}$: it changes only
the weight. This explains why a nonzero \emph{entry} was enough
to test a piece on its own, but we want an \emph{identity matrix}
before we put the jumps back.

\Cref{lem:infinitesimal-leading} builds larger matrices with the
corresponding property for a whole list of pieces. Keep a separate
pair of matrix indices for each piece. At the first power $t^e$
surviving across the possible jump sequences, their joint contribution
for a given sequence is a scalar weight times
$I\otimes\cdots\otimes I$, possibly zero. The identity factors say
that each piece leaves its incoming coordinate unchanged at this
coefficient. The scalar is one weight for the whole sequence; it may
depend on all the pieces together. 
At least one sequence has a nonzero weight at this power of $t$.
That weight is an ordinary polynomial in the samples. This is where
we apply the sharing lemma above. We choose at most $p$ samples that
keep this one weight nonzero.

\paragraph*{Turning the jumps into a word.}
Suppose a piece using sample 2 is followed by a jump on $a$, a piece
using sample 1, a jump on $b$, and a final piece using sample 3. Fix
the final sample to be 3. Record each jump by the sample it leaves
and the letter it reads. Our shorter word is $(2,a)(1,b)$. Its two
letters, together with the final sample, specify all three block
visits in order.

For the length-eight word we can draw the two descriptions side by side:
\[
  \underbrace{ab}_{2}\ \boxed a\ \underbrace{ba}_{1}\ \boxed b\
  \underbrace{aa}_{3}
  \qquad\longmapsto\qquad
  (2,a)(1,b)\quad\text{ending in block }3 .
\]
The coefficient of $(2,a)(1,b)$ includes every way of placing these
jumps that uses this route. Collect the scalar weights for all routes
ending in block 3 as coefficients of words in the new letters.
In general we fix the final block of a route whose weight survived
sample sharing. Its word then has a nonzero coefficient in the new
polynomial $g$ (\cref{eq:jump-pairs}).
Its degree is the number of marks, hence below $D$. Its size still matters: the shorter
test would be of little use if we had to give $g$ an enormous machine.
At a cut of a jump word, the original state still separates the prefix
from the suffix. Taking the \emph{same} coefficient $t^e$ for every
word preserves the resulting rank bound. These are the two facts we
need to apply the shorter test again, now to $g$.

Why use the same power $e$ everywhere? Imagine arranging the
weights in a prefix table whose entries are polynomials in $t$.
Every entry is divisible by $t^e$. Divide the whole table by $t^e$
and set $t=0$ to read off the desired coefficients. Any minor that
was identically zero is still zero, so the rank bound survives.
This is the width estimate in \cref{lem:jump-reduction}.
The proof of \cref{lem:jump-reduction} explains why a common power of
$t$ preserves the rank bound.

\paragraph*{How both tests fit in the same matrix.}
Write $Z_{i,a}$ for the matrix that reads $a$ inside sample $i$
and $U_{i,a}$ for the matrix that tests the new letter $(i,a)$ in $g$.
With three samples, give the original letter $a$ the single matrix
\[
 M_a=
 \begin{pmatrix}
 Z_{1,a}&0&0\\0&Z_{2,a}&0\\0&0&Z_{3,a}
 \end{pmatrix}
 +z
 \begin{pmatrix}
 U_{1,a}&U_{1,a}&U_{1,a}\\
 U_{2,a}&U_{2,a}&U_{2,a}\\
 U_{3,a}&U_{3,a}&U_{3,a}
 \end{pmatrix}.
\]
Every displayed block is $B$ by $B$. In a product of these matrices,
choosing the first summand means staying in the block. Choosing the
second means taking a jump. Its matrix depends on the block we leave,
so it is repeated across that block row. The variable $z$ counts
jumps, including jumps back to the same block.

For the two-jump example, take the coefficient of $z^2$ and $t^e$
and sum the output blocks ending in block 3. The first coefficient
selects all placements of two jumps. The second leaves identity
factors at the pieces. For the indicated route, what remains is its
scalar weight times $U_{2,a}U_{1,b}$, in precisely that order.
Here is the multiplication behind that statement. Write $h$ for the
joint weight of this route. Inserting the two jumps into its selected
coefficient gives
\[
 h(I\otimes I\otimes I)
   \quad\longmapsto\quad h\,I U_{2,a} I U_{1,b} I
   = h\,U_{2,a}U_{1,b}.
\]
All three visits together supply the one number $h$. The two jump
matrices are free to do a second computation on those very coordinates.
Summing the routes gives $g(U)$. If this is nonzero, at least one
block of the original evaluation is nonzero. The pieces and the jumps
each used $B$ coordinates, and they used them \emph{inside the same
block}. With $p$ samples the total order is $pB$. Allocating a second
independent $B$-coordinate index in every block would have cost $pB^2$.

For example, imagine that the two jump matrices on our route are
$U_{2,a}=E_{12}$ and $U_{1,b}=E_{21}$ (with $B\ge2$).
Reading them in order gives $E_{11}$; reading them in reverse gives
$E_{22}$. A scalar weight from the pieces leaves this distinction
intact. This example illustrates how the jumps remember order.
For the proof we choose the $U$'s by applying the degree-below-$D$
test to $g$. Equation~\eqref{eq:jump-reuse} then gives the payoff:
a nonzero entry of $g(U)$ is a nonzero coefficient in a sum of
blocks of $f(M)$. Thus the original polynomial survives at order $pB$.

\paragraph*{Counting the rounds.}
Keep one size budget for the recursion. A shorter jump polynomial may
need more states at a cut, but its degree drops enough to pay for
them. The formal proof checks this using the quantity $w(d+1)^3$,
where $w$ is the maximum cut rank and $d$ is the degree.
For a jump word, the machine may have to remember which
original layer the last jump came from. There are $d+1$ possible
layers, so the new width can grow to $(d+1)w$. But if there are $m$
pieces, the new degree is only $m-1$. The formal induction checks
that the new width times $m^3$ fits the old budget
(\eqref{eq:jump-induction}).
Its initial
value is at most $s^4$. Thus at each round the number of blocks is bounded by the
same $O(\log s)$ factor. If $B(D)$ is a sufficient matrix order for
degrees below $D$ within this budget, we have
\[
                    B(D^2)\le O(\log s)\,B(D).
\]
After $j$ rounds the limit is
$2^{2^j}$. Degree below two already admits scalar tests, and an
$s$-vertex ABP has degree below $s$. We therefore need only
$O(\log\log s)$ rounds for large $s$. The formal induction starts
with a larger range supplied by the path test. Either way the total
order is
\[
             (O(\log s))^{O(\log\log s)}
                    =2^{O((\log\log s)^2)}.
\]

\paragraph*{Returning to rational coefficients.}
The construction above works in characteristic two. 
Next, we move to an arbitrary field of characteristic zero.
Take a nonzero homogeneous component with rational coefficients.
Clear its denominators and divide the integer coefficients by their
greatest common divisor. At least one coefficient is now odd, so the
component survives modulo two. For example, reducing
$2ab-2ba$ immediately would erase both words. Dividing by two first
leaves $ab-ba$, whose two words both survive.
Its cut ranks can only decrease.
If it had vanished on all rational matrices of the claimed order,
every coefficient of its generic matrix evaluation would have been
zero and would still be zero modulo two. The test we just built gives
a nonzero coefficient. Thus the rational component is detected as
well. Multiplying every letter matrix by a common variable separates
the degrees and passes detection to the entire polynomial. The proof
also gives the transfer for any characteristic-zero field.
For that last step, regard the word coefficients themselves
as unknowns. Having small cut ranks and vanishing on generic matrices
both amount to polynomial equations with integer coefficients.
The end of \mbox{\cref{sec:recursive-jumps}} uses Hilbert's Nullstellensatz
to pass from the fact that their
only solution in the algebraic closure of the two-element field is
zero to the same conclusion in characteristic zero.

\section{Proof of the ABP bound}\label{sec:recursive-jumps}

Fix an ABP as in \cref{thm:jump-abp}. The rank, the matrix order,
and the degree play different roles in the proof. The rank measures how
much information crosses a cut in the input word. The matrix order is
what we pay for a test. The degree is what decreases when we pass to
the pieces and the jumps.

\subsection{Ranks of the prefix tables}\label{sec:cut-ranks}

Split all words of length $d$ after the $i$-th letter. Make a
table with prefixes $u$ as rows, suffixes $v$ as columns, and the
coefficient of $uv$ in cell $(u,v)$. For $xy-yx$, cutting after the
first letter gives
\[
 \begin{array}{c|rr}
       & x & y\\\hline
     x & 0 & 1\\
     y & -1 & 0
 \end{array}.
\]
The two rows are linearly independent. Knowing the row for the prefix
$x$ tells us nothing about the row for $y$. In contrast, if every path
at the cut passes through a single state, each row is a multiple of
that state's row of suffix coefficients, so the table has rank at most
one.

\begin{theorem}[Nisan's rank characterization~\cite{Nisan91}]
\label{thm:nisan-ranks}
Let $f$ be a nonzero homogeneous noncommutative polynomial of degree
$d\ge1$ over a field. In a homogeneous layered ABP for $f$ with
linear edge labels, layer $i$ needs at least as many vertices as the
rank of the prefix table $(f[uv])_{|u|=i,\,|v|=d-i}$. One ABP attains
these ranks at every layer simultaneously.
\end{theorem}
Nisan states Theorem~1 of~\cite{Nisan91} for the total size of an ABP
over the reals. The minimum size is the sum of the prefix-table ranks.
His proof bounds the number of vertices at each layer separately.
An ABP attaining the sum must therefore attain every layer bound at
once. We give the argument over an arbitrary field, since we will use
it in characteristic two.

\begin{proof}
In general a layer of $s$ states gives a factorization of the table.
The first factor has one column for each state and records the weight
of reaching it on $u$. The second has one row for each state and records
the weight of finishing on $v$. Multiplying them sums the contributions
from the $s$ possible states at the cut. Thus the rank is at most $s$.
Conversely we may store a basis for the rows at each cut. Reading a
letter $a$ takes the row for $u$ to the row for $ua$ by keeping just
the suffixes starting with $a$ and deleting that initial $a$ from
their labels. This linear operation respects every dependence between
rows. Starting with the empty prefix and finishing with the empty
suffix therefore computes the same coefficients using exactly the ranks
as layer widths.
\end{proof}

\paragraph*{Width and detecting order.}
Write $[p]=\{1,\ldots,p\}$ for the possible block labels.
For a nonzero homogeneous polynomial $f$ of degree $d$ write
\[
   w(f)=\max_{0\le i\le d}\rank(f[uv])_{|u|=i,\ |v|=d-i}
\]
and let $\nu(f)$ denote its least detecting order on generic
matrices. Thus $\nu(f)=\kappa(f)+1$. The row spaces of these coefficient
matrices give a homogeneous layered representation with at most
$w(f)$ states per layer and at most $(d+1)w(f)$ states in all.
A polynomial on a fixed interval of layers, with an arbitrary
starting row and ending column, still has width at most $w(f)$.
Indeed each cut factors through the corresponding layer. All
these statements hold over field extensions. Logarithms in this
section have base two.

\paragraph*{The width budget supplied by an ABP.}
Choose a nonzero homogeneous component $f_d$. Every path uses at most
$s-1$ edges, and each edge contributes at most one letter, so $d<s$.
We claim that every prefix table of $f_d$ has rank at most $s$, even
when edges have constant terms.

Expand a path product by choosing a single term from each edge label.
A term spelling $uv$, with $|u|=i>0$, has a unique cut immediately
after the edge supplying its $i$-th letter. For each vertex $q$, let
$L_q(u)$ sum the weights of prefixes ending at $q$ on that last letter.
Let $R_q(v)$ sum the weights of all paths from $q$ to the sink spelling
$v$, including any constant steps. Then the coefficient of $uv$ is
$\sum_q L_q(u)R_q(v)$. Cutting immediately after the letter assigns
any following constant steps to the suffix, so each term is counted
once. This factors the table through $s$ vertices. The cut at $i=0$
has just one row.

Consequently $w(f_d)(d+1)^3\le s^4$. This is the initial budget
for the induction. In the shorter polynomial on the jumps the width
may increase, but the drop in degree will keep this same budget valid.

\subsection{A path test}\label{sec:unconditional}

\paragraph*{One coordinate for each position.}
Fix a word $a_1\cdots a_d$ with nonzero coefficient in a
homogeneous component $f_d$. Number $d+1$ coordinates from $0$ to $d$.
Let $E_{ij}$ have a single $1$ at $(i,j)$ and zeros elsewhere. For each
letter $a$, set $M_a=\sum_{i:\,a_i=a}E_{i-1,i}$. The only route from
$0$ to $d$ follows the edges in order. Thus the $(0,d)$ entry of
$f_d(M)$ equals the chosen coefficient. For $d=0$ the empty word gives
the identity matrix. This construction will start the recursion.

\paragraph*{One coordinate for each visit.}
Break a word into pieces separated by marked letters, called jumps.
Read each piece inside a block of $B$ coordinates. Suppose four pieces
visit blocks $A,C,A,C$ in order. Both the first and the third jump
go from $A$ to $C$. Their endpoints alone cannot tell us which comes
first. Number the visits $1,2,3,4$ inside their respective blocks.
Give the jumps the within-block matrices $E_{12},E_{23},E_{34}$.
If the intervening pieces preserve the coordinate, starting at $1$
forces the first jump to use $E_{12}$. At $2$ the only possible
departure uses $E_{23}$, and at $3$ it uses $E_{34}$. This works for
as many visits as there are coordinates inside a block.

Why may we assume the pieces preserve a coordinate? Setting every
letter to a scalar would erase $xy-yx$. Instead, temporarily work in
characteristic two, where $1+1=0$, and use matrices depending on a
variable $t$. For example, take $X=rI+tE_{21}$ and $Y=sI+tE_{12}$
of order two. Direct multiplication gives $XY-YX=t^2 I$: the first
nonzero coefficient retains the commutator and preserves both
coordinates. For a block of any power-of-two order, a change of
variables gives the same property for the joint test on all the
pieces. At its first surviving power of $t$ their contribution is a
scalar times identity matrices, one per piece
(\cref{lem:infinitesimal-leading}). Those coordinates are now free to
carry any matrices we choose on the jumps.

\subsection{Why the first coefficient preserves every coordinate}\label{sec:infinitesimal-blocks}

Characteristic two means $1+1=0$. Formal variables still distinguish
polynomials: $t^2-t$, for example, is a nonzero polynomial even though
both elements of the two-element field are roots. Throughout this proof
we test matrices with formal variable entries. This convention is what
allows us to enlarge the field whenever we need more scalars.

Work over an infinite field $K$ of characteristic two. In the case
of a finite field, first extend it to an infinite one. All questions
here are about formal polynomial identities, which are unchanged
under such extension. Write $B=2^b$ and consider the $B$-dimensional
space
\[
        E=K[u_1,\ldots,u_b]/(u_1^2,\ldots,u_b^2).
\]
Its basis consists of the products $u^\gamma$ with
$\gamma\in\{0,1\}^b$. Write $L_i$ for multiplication by $u_i$
and $\partial_i$ for differentiation in $u_i$. Differentiation passes to
the quotient because the derivative of $u_i^2$ is zero.
In particular $L_i^2=\partial_i^2=0$ and $\partial_iL_i-L_i\partial_i=I_B$.
Operators at different indices commute.

To avoid confusion with the letters $x,y$, we write $\xi_i,\eta_i$ for
commuting scalar variables.
For independent variables $\xi_i,\eta_i,t$ set
\[
  X_i=\xi_i I_B+tL_i,\qquad Y_i=\eta_i I_B+t\partial_i,\qquad
  Q_{\alpha\beta}=X^\alpha Y^\beta
        \quad(\alpha,\beta\in\{0,1\}^b).
\]
For example, on $1,u_1$ the first pair for $b=1$ is
\[
              X_1=\begin{pmatrix}x_1&0\\t&x_1\end{pmatrix},
      \qquad  Y_1=\begin{pmatrix}y_1&t\\0&y_1\end{pmatrix}.
\]
This is the pair of order two from the overview in \cref{sec:degree-square}.
Their commutator is $t^2 I_2$. Its first nonzero coefficient
still preserves both indices.

\begin{lemma}\label{lem:infinitesimal-basis}
The $Q_{\alpha\beta}$ are a basis of the full matrix algebra
over $K(\xi,\eta,t)$. Every product of them is a linear combination
of basis elements over the polynomial ring $K[\xi^2,\eta^2,t]$,
where $\xi^2,\eta^2$ denote the individual squares. At $t=0$,
\[
                   Q_{\alpha\beta}(0)=\xi^\alpha \eta^\beta I_B .
\]
The $B^2$ scalars on the right are linearly independent over
$K[\xi^2,\eta^2]$.
\end{lemma}
\begin{proof}
The operators $L^\alpha \partial^\beta$ are linearly independent.
In a putative relation, apply the operators to $u^\gamma$ in
order of increasing $|\gamma|$. Terms with $\beta$ outside
$\gamma$ vanish, and all coefficients with $|\beta|<|\gamma|$
have already vanished. The remaining outputs for $\beta=\gamma$
are the distinct $u^\alpha$. As there are $B^2$ operators, this
is a basis. Expanding
$(X-\xi I)^\alpha(Y-\eta I)^\beta=t^{|\alpha|+|\beta|}L^\alpha \partial^\beta$
proves the basis claim for $Q$.

To put a product in order use $Y_iX_i=X_iY_i+t^2 I_B$.
Repeated powers reduce by 
$X_i^2=\xi_i^2 I_B$ and $Y_i^2=\eta_i^2 I_B$.
This proves the coefficient assertion without dividing by $t$.
Finally $\xi^\alpha \eta^\beta$ have distinct exponent vectors
modulo two. Multiplying by polynomials in the individual squares
keeps those classes disjoint.
\end{proof}

At one visit, for every letter $a$ take the tuple
\begin{equation}\label{eq:infinitesimal-tuple}
               Z_a=\sum_{\alpha,\beta}
                    c_{a,\alpha,\beta}Q_{\alpha\beta}
\end{equation}
with fresh independent commuting coordinates $c$. Denote the
parameter list $(\xi,\eta,c)$ by $\theta$. At different visits use
independent lists $\theta_i$ and the \emph{same} variable $t$.
A nonzero polynomial in the entries of independent generic
matrices remains nonzero after this substitution, since over
the field of the $\xi,\eta,t$ it is an invertible linear change of
the coordinates of each matrix.

At several visits we keep a separate pair of row and column indices for
each matrix. The tensor product $A\otimes B$ stores all products
$A_{ij}B_{kl}$ in one array. An array proportional to
$I_B\otimes I_B$ has the same value wherever $i=j$ and $k=l$,
and is zero elsewhere. The next lemma gives this property for any
number of visits.

\begin{lemma}\label{lem:infinitesimal-leading}
For coefficients $a_{w_1,\ldots,w_m}\in K$ of finite support,
consider
\[
        F=\sum_{w_1,\ldots,w_m}a_{w_1,\ldots,w_m}
                     Z_{1,w_1}\otimes\cdots\otimes Z_{m,w_m},
\]
where $Z_{i,w}$ is the ordered product along $w$ at visit $i$.
If $F\ne0$, its first nonzero coefficient in $t$ has the form
\[
              P(\theta_1,\ldots,\theta_m) I_B^{\otimes m}
              \qquad\text{for a nonzero polynomial }P .
\]
\end{lemma}
\begin{proof}
Use \cref{lem:infinitesimal-basis} separately on the $m$ factors.
The coefficients in the tensor product of the $Q$ bases are
polynomials in $t$, the $c$ coordinates, and the squares of all
$\xi,\eta$ coordinates. Let $e$ be the least exponent of $t$ occurring
in any of these coefficients. At $t^e$ we may replace every
basis element by its value at zero. The resulting scalar
multipliers have distinct parity vectors in the \emph{whole}
list of $\xi,\eta$ variables, because the visits have independent
lists. Thus their combination is nonzero. No earlier term can
occur, as all the basis entries are polynomials in $t$.
\end{proof}

\subsection{Sharing the parameter lists}\label{sec:list-bound}

For a polynomial in several lists of variables, its coefficient table
at a cut has left monomials as rows and right monomials as columns.
Each entry is the coefficient of the product of those two monomials.
In this lemma a list is the set of parameters for one visit. Giving
two visits the same parameters lets them share a matrix block.

\begin{lemma}[Sharing lists at bounded rank]\label{lem:shared-lists}
Let $H$ be a nonzero polynomial in $m$ independent ordered lists of
the same type. Write $r_i$ for the coefficient rank after list $i$,
including $r_0=1$, and $R=\sum_{i=0}^{m-1}r_i$. There is an assignment
of the $m$ lists to at most $1+\lfloor\log_{4/3}R\rfloor$ distinct
generic lists for which $H$ remains nonzero.
\end{lemma}

The proof uses the sum of ranks as a count of the work left. Each
round assigns some positions a common list. If an attempted assignment
would give zero, it can still tell us that a rank at an unassigned
position has dropped. Counting both kinds of progress lets one round
remove at least a quarter of the work.
\begin{proof}
In one round, introduce a fresh generic list $y$ and work over the
field containing its entries. For $S\subseteq[m]$, replace the lists
at the positions in $S$ by $y$. Call $S$ feasible if the resulting
polynomial is nonzero and denote its ranks at the original cuts by
$r_i(S)$. These ranks are nonincreasing under inclusion, since
substitution acts by linear maps on the two sides of each cut.
If $A\subseteq[i]$ and $B\subseteq[m]\setminus[i]$ have infeasible
union, then
\begin{equation}\label{eq:jump-conflict}
                     r_i(A)+r_i(B)\le r_i .
\end{equation}
Indeed, for the original coefficient matrix $M$, let $\Phi,\Psi$ be the
two substitution maps. Then $\Phi M\Psi=0$, so the image of $M\Psi$ lies in
the kernel of $\Phi$ on the image of $M$. This kernel has dimension
$r_i-\rank(\Phi M)$.

Charge each position to the cut immediately before it. If we select
that position we can forget its cut. Otherwise count the rank we
saved there. Thus define
\[
 b_i(S)=
 \begin{cases}
 r_i & i+1\in S,\\
 r_i-r_i(S) & i+1\notin S,
 \end{cases}
 \qquad F_t(S)=\sum_{0\le i<t} b_i(S).
\]
These scores are nondecreasing under inclusion. We will find a
feasible $S$ with $F_m(S)\ge R/4$.

Process the positions in order. Start with $S_0=\varnothing$ and
write $v_i=F_i(S_i)$. At step $t$ consider keeping $S_{t-1}$ or
taking any feasible $S_i\cup\{t\}$ with $0\le i<t$. The latter
choice lets us undo earlier selections. Let $V_t$ be the largest
score $F_t$ among these options. If 
$V_t-v_{t-1}\ge r_{t-1}/2$
choose a maximizing option as $S_t$. Otherwise keep $S_{t-1}$.
In particular
\[
  v_t-v_{t-1}\ge b_{t-1}(S_{t-1}),\qquad
  v_t\ge V_t-r_{t-1}/2 .
\]
Whenever we change the set the gain is at least $r_{t-1}/2$.

To prove $v_t\ge\frac14\sum_{i<t} r_i$ by induction, let $c<t$
be the largest index for which $S_c\cup\{t\}$ is feasible.
Such an index exists because replacing just one list renames its
variables. If $c=t-1$ we gain the full $r_{t-1}$. Otherwise the
set changed at step $c+1$, since $S_{c+1}\cup\{t\}$ is infeasible.
We have two estimates for the gain since $c$,
\[
 \begin{aligned}
 v_t-v_c&\ge \tfrac12 r_c+\sum_{c<i<t} b_i(S_i),\\
 v_t-v_c&\ge \tfrac12 r_{t-1}+\sum_{c<i<t-1} b_i(\{t\}).
 \end{aligned}
\]
The first adds the actual gains. The second uses the option
$S_c\cup\{t\}$, allowing the stated slack in $v_t$.
For each $c<i<t-1$, \eqref{eq:jump-conflict} gives
$b_i(S_i)+b_i(\{t\})\ge r_i$. Adding the two estimates gives
$v_t-v_c\ge\frac14\sum_{c\le i<t}r_i$, proving the induction.

The cuts before unselected positions are exactly the cuts counted
in the next round. Their new ranks sum to at most $3R/4$. Repeat
with a fresh list each time, treating earlier lists as coefficients.
After the claimed number of rounds the sum is less than one.
Any remaining position would contribute at least one, proving the claim.

\end{proof}

\subsection{The reduction to a shorter polynomial}

We now build a polynomial whose letters record the jumps.
To apply the same test to this shorter polynomial, we need to bound
the ranks of its prefix tables as well as its degree.

\paragraph*{The tensors for all jump words.}
Think of a tensor of $m$ matrices as a table with one pair of indices
per visit. For example, the entry of $A\otimes B$ indexed by $(i,j)$
and $(k,l)$ is $A_{ij}B_{kl}$. Keeping these indices separate lets us
postpone the choice of how to connect the end of one piece to the
start of the next.
Work in characteristic two. Let $f$ have a homogeneous layered
representation on $N$ states, with row $\lambda$, letter matrices
$A_a$ and column $\rho$. Fix $2\le m\le d+1$ and a power of two
$B$, possibly $1$. Use the tuples $Z_a(\vartheta,t)$ of
\eqref{eq:infinitesimal-tuple} at order $B$. For $B=1$ the basis
consists just of the identity. For \emph{every} sequence
$\mathbf a=(a_1,\ldots,a_{m-1})$ of jump letters form
\begin{equation}\label{eq:jump-ordered-tensor}
 F_{\mathbf a}=
 \sum_{w_1,\ldots,w_m}
     f[w_1a_1w_2\cdots a_{m-1}w_m]\,
               \bigotimes_{\ell=1}^{m} Z_{w_\ell}(\vartheta_\ell,t).
\end{equation}
The lists $\vartheta_\ell$ are independent, with $t$ shared.
All piece lengths summing to $d-m+1$ are included.

\begin{lemma}\label{lem:jump-reduction}
If some $F_{\mathbf a}$ is nonzero, put
\[
               p=\min\{m,\ 1+\lfloor\log_{4/3}(mN)\rfloor\}.
\]
There is a nonzero homogeneous polynomial $g$ on the alphabet
$[p]\times\Sigma$, over a purely transcendental extension of the
ground field, with
\[
     \deg g=m-1,\qquad w(g)\le N,\qquad
                  \nu(g)\le B\ \Longrightarrow\ \nu(f)\le pB .
\]
\end{lemma}

\begin{proof}
\paragraph*{A common exponent for all jump words.}
Let $e$ be the least exponent of $t$ occurring in an entry of
any of the tensors in \eqref{eq:jump-ordered-tensor}.
By \cref{lem:infinitesimal-leading}, for every $\mathbf a$,
\begin{equation}\label{eq:jump-common}
 [t^r]F_{\mathbf a}=0\quad(0\le r<e),\qquad
 [t^e]F_{\mathbf a}=H_{\mathbf a}(\vartheta_1,\ldots,\vartheta_m)
                                      I_B^{\otimes m}.
\end{equation}
Choose $\mathbf a_*$ with $H_{\mathbf a_*}\ne0$.
The equations hold first in independent variables. They continue
to hold under any identification of the lists, though a particular
$H_{\mathbf a}$ may become zero.

\paragraph*{Choosing the blocks.}
For one list define the $N$ by $N$ matrix
\[
             R(\theta,t)=\sum_{|w|\le d}
                      (Z_w(\theta,t))_{11}\,A_w .
\]
Taking entry $(1,1)$ at every factor of $F_{\mathbf a}$ gives
\[
      \lambda R(\vartheta_1,t)A_{a_1}R(\vartheta_2,t)
                   \cdots A_{a_{m-1}}R(\vartheta_m,t)\rho .
\]
The layers enforce the total degree. At any cut between lists the
matrix of coefficients in the left and right monomials has rank
at most $N$ over $K(t)$, where $K$ is the ground field.
Every entry is divisible by $t^e$. Divide the whole matrix by
$t^e$ and set $t=0$. All minors of order $N+1$ still vanish.
Hence the coefficient ranks of $H_{\mathbf a_*}$ are at most $N$.

Their sum, counting the cut before each position, is at most $mN$.
By \cref{lem:shared-lists}, or simply by keeping all
$m$ lists, we can use $p$ independent lists $\theta_1,\ldots,\theta_p$ and
choose $i_1^*,\ldots,i_m^*\in[p]$ so that
\[
             H_{\mathbf a_*}(\theta_{i_1^*},\ldots,\theta_{i_m^*})
                              \ne0 .
\]
Any smaller $p$ giving such a nonzero specialization works as well.
This step puts no restriction on $m$ relative to $B$.

\paragraph*{A polynomial on pairs.}
Fix the final block $c=i_m^*$ and work over
$\mathbb L=K(\theta_1,\ldots,\theta_p)$. The variable $t$ is
independent of this field. Give $g$ the coefficients
\begin{equation}\label{eq:jump-pairs}
   g[(i_1,a_1)\cdots(i_{m-1},a_{m-1})]
     =H_{\mathbf a}(\theta_{i_1},\ldots,\theta_{i_{m-1}},\theta_c)
\end{equation}
and zero coefficients at other lengths. Our choice of labels
makes at least one of these coefficients nonzero.

To bound the width, use the array indexed by all words of pairs
of length $m-1$ with entries
\[
        \lambda\left(\prod_{\ell=1}^{m-1}
                R(\theta_{i_\ell},t)A_{a_\ell}\right)
                R(\theta_c,t)\rho .
\]
At a cut of the word, the row depends only on the prefix of
pairs, and the column only on the suffix and the fixed final
factor. Thus the whole coefficient matrix, allowing \emph{both}
the letters and the labels to vary, has rank at most $N$ over
$\mathbb L(t)$. By \eqref{eq:jump-common} we can again divide by
$t^e$ and specialize at zero. This gives exactly the cut matrix
of $g$, proving $w(g)\le N$. Choosing a separate exponent for
each sequence would not justify this rank argument.

\paragraph*{Both tests in one tuple.}
Take generic $B$ by $B$ matrices $U_{i,a}$ over $\mathbb L$,
independent of $t$, and a new variable $z$. Use $p$ by $p$ blocks
of order $B$ for the letter matrices of $f$. Set
\[
          M_a[i,j]=\mathbf 1_{i=j} Z_a(\theta_i,t)+zU_{i,a}
                        \qquad (i,j\in[p]).
\]
In each block row the jump matrix is the same at every destination,
including the diagonal. Sum the output blocks in column $c$.
We claim that
\begin{equation}\label{eq:jump-reuse}
          [t^e z^{m-1}]\sum_{i=1}^p f(M)[i,c]=g(U).
\end{equation}

Indeed a term of degree $m-1$ in $z$ chooses exactly $m-1$
positions for the jumps. The other positions stay in their
current blocks. The initial block and every intermediate block
are summed freely, and the last is $c$. For fixed source labels
$i_1,\ldots,i_{m-1}$ and letters $\mathbf a$, the contribution
is the tensor $F_{\mathbf a}$ specialized to these lists and
the last list $\theta_c$, followed by the linear map
\[
     T_1\otimes\cdots\otimes T_m\longmapsto
         T_1U_{i_1,a_1}T_2\cdots U_{i_{m-1},a_{m-1}}T_m .
\]
Consecutive jumps have an empty intervening word and give $I_B$
there. Repeated letters cause no factorial, since the positions
are taken in their order in the word. The map is independent
of $t$. Taking $[t^e]$ now replaces the tensor by the right side
of \eqref{eq:jump-common}, so this contribution is the coefficient
in \eqref{eq:jump-pairs} times the ordered product of the $U$'s.
Summing proves \eqref{eq:jump-reuse}.

If $\nu(g)\le B$, padding gives $g(U)\ne0$. At least one output
block of $f(M)$ is then nonzero. A formal identity at order $pB$
would persist over the extension under this substitution. This
proves the implication.
\end{proof}

For a small example of the second test, take $f=ab-ba$ and make both
letters jumps. All three intervening pieces are empty, so each acts
as the identity and a single block label suffices. The polynomial on
the jumps is $U_aU_b-U_bU_a$. Scalar jumps would cancel. With
$U_a=E_{12}$ and $U_b=E_{21}$ of order two, the result is $I_2$ in
characteristic two. The ordered product distinguishes the two routes
even though there is only one label.

\subsection{The induction and the change of characteristic}

The last step for a general characteristic-zero field uses the following
form of Hilbert's Nullstellensatz. It converts a fact about solutions
of polynomial equations into an identity between polynomials.

\begin{theorem}[Hilbert's Nullstellensatz]
\label{thm:nullstellensatz}
Let $h_1,\ldots,h_s,g$ be polynomials over an algebraically closed
field. If $g$ vanishes at every common zero of $h_1,\ldots,h_s$,
then for some integer $e\ge1$ there are polynomials $a_1,\ldots,a_s$
over the same field such that $g^e=\sum_{i=1}^s a_i h_i$.
\end{theorem}

\begin{proof}[Completion of the proof of \cref{thm:jump-abp}]
We need one budget for the entire recursion. The new word of jumps is
shorter, but a single layer for that word may need to remember the
original layer where a jump occurred. Its width may therefore grow.
The product $w(f)(d+1)^3$ allows this trade: the decrease in length
pays for the extra width. We will verify that inequality separately
for each recursive call.

For an integer $T\ge2$ set
\[
   L=\lceil\log T\rceil,\qquad P=2^{\lceil\log(1+3L)\rceil},
      \qquad D_j=P^{2^j}\quad(j\ge0).
\]
We prove simultaneously over all characteristic-two fields and all finite alphabets that
\begin{equation}\label{eq:jump-induction}
      d<D_j,\qquad w(f)(d+1)^3\le T
                    \quad\Longrightarrow\quad \nu(f)\le P^{j+1} .
\end{equation}
Keeping the same $T$ will allow the width to grow in the call
on the jumps. We start with the whole degree range below $P$.
For $j=0$ a path of $d+1\le P$ states reading one supported word
suffices. Each letter matrix has a one on exactly those edges of
the path bearing that letter. The entry from start to finish reads
the chosen coefficient.

Suppose $j>0$. Write $D=D_{j-1}$, $B=P^j$ and $w=w(f)$.
We may suppose $D\le d<D^2$, since smaller degrees are already
covered. Put $m=\lceil(d+1)/D\rceil$, so $2\le m\le D$.

\paragraph*{First call, on the pieces.}
In a supported word mark the letters at positions $D,2D,\ldots,
(m-1)D$. Each of the $m$ pieces has length below $D$.
Temporarily use the prescribed lengths in
\eqref{eq:jump-ordered-tensor}. The resulting tensor of word
coefficients is nonzero. Evaluate the pieces on independent
generic tuples of order $B$, one piece at a time. At each step
fix the later words to witness nonvanishing. The coefficients
selected earlier give a row at the start of the current piece.
Its polynomial has width at most $w$ and degree below $D$, so
the first induction call supplies a nonzero entry and monomial
coefficient to retain. An empty piece contributes the identity.

This yields a nonzero tensor on the independent tuples. The
piece lengths are separate degrees in their entries, so removing
the length restrictions preserves nonvanishing. The invertible
change of variables in \eqref{eq:infinitesimal-tuple} preserves
it as well. This proves the hypothesis of \cref{lem:jump-reduction}.

\paragraph*{Second call, on the jumps.}
Use the layered representation on $N\le(d+1)w$ states. The lemma
gives a nonzero $g$ of degree $m-1<D$ and width at most $N$.
To check the budget, observe that
\[
       d+1\ge(m-1)D+1\ge(m-1)m+1\ge m^{3/2}.
\]
The last inequality follows from $3\ge 2^{3/2}$ when $m=2$
and $m-1\ge\sqrt m$ when $m\ge3$. Consequently
\[
          w(g)m^3\le w(d+1)m^3\le w(d+1)^3\le T .
\]
The second induction call, now over the coefficient field of $g$ and the alphabet $[p]\times\Sigma$,
gives $\nu(g)\le B$. This is why the induction ranges over all
finite alphabets; the bound in \eqref{eq:jump-induction} does not
depend on the alphabet. The first call likewise uses the hypothesis over
the field extended by the earlier parameter lists. Since $mN\le w(d+1)^2\le T$ and
$(4/3)^3>2$, the number of blocks satisfies $p\le1+3L\le P$.
The lemma gives $\nu(f)\le pB\le P^{j+1}$.
This proves \eqref{eq:jump-induction}.

\paragraph*{Rational coefficients.}
Clear denominators in a nonzero homogeneous component and divide by
the common divisor of its integer coefficients. Some coefficient is
odd, so the component survives reduction modulo two. Every zero minor
of a cut matrix remains zero. Hence the width budget is still valid
and the characteristic-two induction detects the reduction. A generic
matrix identity over the rationals would remain an identity after
reduction, which proves the desired implication.

\paragraph*{Arbitrary characteristic-zero coefficients.}
For completeness, fix the alphabet, degree and layer widths.
Regard the word coefficients as unknowns. Impose all minors
expressing the cut rank bounds and all coefficients of the
generic identity at order $P^{j+1}$. These are homogeneous equations
over the integers. Over the algebraic closure of the two-element
field their only common zero is the origin by the cut-space
construction and the characteristic-two proof.

Each coordinate variable vanishes at the origin.
By Hilbert's Nullstellensatz (\cref{thm:nullstellensatz}) applied to each coordinate,
the ideal over that algebraic closure
contains a positive power of each unknown. 
Hence in some sufficiently large degree every monomial belongs to the ideal. 
The coefficient vectors of all monomial multiples of the equations in that degree
span the whole homogeneous space. A full-size minor witnessing this
is nonzero modulo two, so the same integer minor is nonzero in
every characteristic-zero field. The equations therefore have
only the zero solution there too.

\paragraph*{Returning to the given ABP.}
The prefix table factorization in \cref{sec:cut-ranks} gives
$w(f_d)\le s$ and $d<s$ for every nonzero component of our $s$-vertex
ABP. Take $T=\max(2,s^4)$ and the least $j\ge0$ with $P^{2^j}\ge s$.
Then \eqref{eq:jump-induction} detects this component at order
$k=P^{j+1}$. For large $s$ we have $P=O(\log s)$ and
$j=O(\log\log s)$, whence
\[
                 \log_2 k=(j+1)\log_2 P=O((\log\log s)^2).
\]
Finally, substituting $tX$ into the whole polynomial gives coefficient
$f_d(X)\ne0$ at $t^d$ on generic matrices. At least one entry of
$f(tX)$ is therefore a nonzero polynomial. Since the field is infinite,
there are entries and a scalar $t$ in the field at which it stays
nonzero. This gives the required substitution for $f$.
\end{proof}

\section{Special Case: Bounded Width}\label{sec:bounded-width}

The transfer in \cref{sec:bw} counts all the vertices of an ABP.
For a layered program we can ask a different question: how much can
pass from one layer to the next? 
In this section, we show a bound on the detecting dimension in terms of the width of an ABP.

\begin{theorem}[Detecting dimension at bounded width]\label{thm:bounded-width}
Let a homogeneous layered ABP over a characteristic-zero field compute
a nonzero polynomial $f$ in any finite alphabet. Suppose its edges have
homogeneous linear labels and each layer has at most $w\ge1$ vertices.
Then
\[
                 \kappa(f)+1=\nu(f)\le (w+1)4^{w-1}.
\]
\end{theorem}
For a $W$-state Moore machine, apply the theorem to its first nonzero
homogeneous component. It suffices that each depth on the shortest
nonzero words has at most $w$ live states, since these are the layers
in \cref{lem:geodesic} after discarding states on no such word.
In particular $w=O(\log\log(W+2))$ gives the conjectured
polylogarithmic dimension. For fixed $w$ the bound is constant,
regardless of the length of a shortest word.

\paragraph*{How can a test see every cut?}
Consider the width-two product
$xy-yx=(x\ \ y)\,(y\ \ {-x})^{\mathsf T}$.
Every scalar test gives zero. Yet if the prefix reads $(x,y)=(1,0)$
and the suffix reads $(x,y)=(0,1)$, their row and column have product
one. A block upper triangular substitution can realize these two
choices in a single test: its two diagonal blocks run the two tests,
and an off-diagonal entry allows a path to cross between them.
In this example take
\[
 X=\begin{pmatrix}t&t\\0&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&0\\0&1\end{pmatrix}.
\]
The upper right entry of $XY-YX$ is $t$. In a longer computation,
weight every step on the first side, including the crossing step,
by $t$. A path that crosses on step $i$ has weight $t^i$.
Reading that coefficient tests the cut after step $i$. One pair of
blocks can therefore distinguish all the cuts.

\paragraph*{What if the test still misses something?}
At a cut the prefix supplies rows and the suffix supplies columns,
with one coordinate per state. If crossing cannot recover missing
rank, the proof finds nonzero spaces of rows and columns whose pairings
all vanish there. They specify state directions that a smaller test
cannot use. To discard such directions we must also keep a larger
test that witnesses the missing rank. Either suitable projections
exist at every cut at once, or one cut supplies an output at which
we can stop early and retain a rank discrepancy. Working with ranks
allows this shorter output to be a matrix.

To count the reductions, think of each state as one matrix block.
At a cut with $w_i$ states, let $u$ count the independent blocks
reached by the prefix, $s$ those distinguished by the suffix, and
$p$ those transmitted by the whole product. The proof assigns the cut
the number $(w_i-u)+(w_i-s)+p$. If we choose a shortest interval
that misses rank, both its prefix and its suffix at each cut already
reach their maximum ranks. Each therefore has rank at least $p+1$.
The number assigned to every cut is at most $2w-2$.

The projections decrease the largest of these numbers by at least one
while retaining a failure at half the test order. A layer by itself
needs order at most $w+1$. Allowing a factor of two for each reduction
gives $(w+1)2^{2w-2}$. Taking the maximum over cuts is why the number
of layers does not enter. \Cref{app:bounded-width} gives the details,
including the case where the product can be stopped early.

\section{Discussion}\label{sec:discussion}

A size-$O(j)$ hierarchy
with loop-free modules can accept
a single word of length $D=2^{\Theta(j)}$ by calling the preceding
module twice at each level. Its characteristic series needs linear
representation dimension at least $D+1$, by the nonzero-truncation
bound in \cref{rem:weighted-first-component}.
Yet this same series is detected by setting both letters to the
number one. There is only one accepted word, so the value is one.
An exponential lower bound on the size of a linear representation
can thus coexist with a detecting matrix of order one.

This suggests a narrower open question. For two inequivalent DHSMs
of total size $n$, can matrices of order $\poly(n)$ always detect the
difference of their characteristic series? A fixed polynomial bound
of this kind would give a $\coRP$ algorithm by the proof of
\cref{thm:main}. It would suffice to exploit the hierarchy in these
particular differences, even if the general Moore and Bogdanov--Wee
conjectures remain open.

What would close the gap between our construction and the conjecture?
If the cost of each squaring step in \cref{sec:recursive-jumps} were
four, starting at degree below two would give $4^j$ coordinates at
degree below $2^{2^j}$. At these limits $4^j=(\log_2(2^{2^j}))^2$: a
constant cost per round would give a fixed power of the logarithm.
Our proof pays for $p$ samples afresh at every round.
\Cref{sec:jump-list-cost} shows examples where a single round of this
construction needs a growing number of samples. Finding a way to
share that cost across rounds is one possible route to a
polylogarithmic bound for ABPs and hence to the Moore conjecture. The
Bogdanov--Wee bound would require the specific order $O(\log s)$ for
$s$-vertex ABPs.

\paragraph*{AI Usage}
The problem formulation and the connection to the PI index of Moore machines was made by the authors.
GPT Astra 6.2 came up with the connection to the Bogdanov--Wee conjecture in algebraic complexity theory.
GPT Astra 6.2 and 6.3 came up with the $2^{O((\log\log s)^2)}$ bound for $s$-vertex ABPs, after a series of human-driven sessions
where the bounds were successively improved, the arguments summarized, and provided to the next session.
Despite our best efforts, we could not find a polylogarithmic bound and we leave the resolution of the conjecture to the future.

\bibliographystyle{plainurl}
\bibliography{references}

\begin{thebibliography}{10}

\bibitem{AKS04}
Manindra Agrawal, Neeraj Kayal, and Nitin Saxena.
\newblock {PRIMES} is in {P}.
\newblock {\em Annals of Mathematics}, 160(2):781--793, 2004.
\newblock URL: \url{https://annals.math.princeton.edu/2004/160-2/p12}, \href
  {https://doi.org/10.4007/annals.2004.160.781}
  {\path{doi:10.4007/annals.2004.160.781}}.

\bibitem{Alur03}
Rajeev Alur.
\newblock Formal analysis of hierarchical state machines.
\newblock In {\em Verification: Theory and Practice}, volume 2772 of {\em
  Lecture Notes in Computer Science}, pages 42--66. Springer, 2003.
\newblock URL: \url{https://www.cis.upenn.edu/~alur/Zohar03.pdf}, \href
  {https://doi.org/10.1007/978-3-540-39910-0_3}
  {\path{doi:10.1007/978-3-540-39910-0_3}}.

\bibitem{ABEGRY05}
Rajeev Alur, Michael Benedikt, Kousha Etessami, Patrice Godefroid, Thomas Reps,
  and Mihalis Yannakakis.
\newblock Analysis of recursive state machines.
\newblock {\em ACM Transactions on Programming Languages and Systems},
  27(4):786--818, 2005.
\newblock URL: \url{https://www.cis.upenn.edu/~alur/toplas2005.pdf}, \href
  {https://doi.org/10.1145/1075382.1075387}
  {\path{doi:10.1145/1075382.1075387}}.

\bibitem{AY01}
Rajeev Alur and Mihalis Yannakakis.
\newblock Model checking of hierarchical state machines.
\newblock {\em ACM Transactions on Programming Languages and Systems},
  23(3):273--303, 2001.
\newblock URL: \url{https://www.cis.upenn.edu/~alur/Fse98.pdf}, \href
  {https://doi.org/10.1145/503502.503503} {\path{doi:10.1145/503502.503503}}.

\bibitem{AL50}
S.~A. Amitsur and J.~Levitzki.
\newblock Minimal identities for algebras.
\newblock {\em Proceedings of the American Mathematical Society},
  1(4):449--463, 1950.
\newblock \href {https://doi.org/10.1090/S0002-9939-1950-0036751-9}
  {\path{doi:10.1090/S0002-9939-1950-0036751-9}}.

\bibitem{ACDM21}
V.~Arvind, Abhranil Chatterjee, Rajit Datta, and Partha Mukhopadhyay.
\newblock Equivalence testing of weighted automata over partially commutative
  monoids.
\newblock In {\em 46th International Symposium on Mathematical Foundations of
  Computer Science (MFCS)}, volume 202 of {\em Leibniz International
  Proceedings in Informatics}, pages 10:1--10:15. Schloss Dagstuhl --
  Leibniz-Zentrum f{\"u}r Informatik, 2021.
\newblock URL:
  \url{https://drops.dagstuhl.de/entities/document/10.4230/LIPIcs.MFCS.2021.10},
  \href {https://doi.org/10.4230/LIPIcs.MFCS.2021.10}
  {\path{doi:10.4230/LIPIcs.MFCS.2021.10}}.

\bibitem{ACGMR23}
V.~Arvind, Abhranil Chatterjee, Utsab Ghosal, Partha Mukhopadhyay, and
  C.~Ramya.
\newblock On identity testing and noncommutative rank computation over the free
  skew field.
\newblock In {\em 14th Innovations in Theoretical Computer Science Conference
  (ITCS)}, volume 251 of {\em Leibniz International Proceedings in
  Informatics}, pages 6:1--6:23, 2023.
\newblock URL:
  \url{https://drops.dagstuhl.de/entities/document/10.4230/LIPIcs.ITCS.2023.6},
  \href {https://doi.org/10.4230/LIPIcs.ITCS.2023.6}
  {\path{doi:10.4230/LIPIcs.ITCS.2023.6}}.

\bibitem{ACM26}
V.~Arvind, Abhranil Chatterjee, and Partha Mukhopadhyay.
\newblock Black-box identity testing of noncommutative rational formulas in
  deterministic quasipolynomial time.
\newblock {\em SIAM Journal on Computing}, 2026.
\newblock Published online June 1, 2026; preliminary version in STOC 2024.
\newblock URL: \url{https://arxiv.org/abs/2309.15647}, \href
  {https://doi.org/10.1137/24M1689508} {\path{doi:10.1137/24M1689508}}.

\bibitem{AJMR19}
Vikraman Arvind, Pushkar~S. Joglekar, Partha Mukhopadhyay, and S.~Raja.
\newblock Randomized polynomial-time identity testing for noncommutative
  circuits.
\newblock {\em Theory of Computing}, 15(7):1--36, 2019.
\newblock URL: \url{https://theoryofcomputing.org/articles/v015a007/}, \href
  {https://doi.org/10.4086/toc.2019.v015a007}
  {\path{doi:10.4086/toc.2019.v015a007}}.

\bibitem{BCNSW23}
Nikhil Balaji, Lorenzo Clemente, Klara Nosan, Mahsa Shirmohammadi, and James
  Worrell.
\newblock Multiplicity problems on algebraic series and context-free grammars.
\newblock In {\em 38th Annual ACM/IEEE Symposium on Logic in Computer Science
  (LICS)}, pages 1--12. IEEE, 2023.
\newblock Full version: arXiv:2304.14145v2.
\newblock URL: \url{https://arxiv.org/abs/2304.14145v2}, \href
  {https://doi.org/10.1109/LICS56636.2023.10175707}
  {\path{doi:10.1109/LICS56636.2023.10175707}}.

\bibitem{BGR01}
Michael Benedikt, Patrice Godefroid, and Thomas Reps.
\newblock Model checking of unrestricted hierarchical state machines.
\newblock In {\em 28th International Colloquium on Automata, Languages and
  Programming (ICALP)}, volume 2076 of {\em Lecture Notes in Computer Science},
  pages 652--666. Springer, 2001.
\newblock URL:
  \url{https://link.springer.com/chapter/10.1007/3-540-48224-5_54}, \href
  {https://doi.org/10.1007/3-540-48224-5_54}
  {\path{doi:10.1007/3-540-48224-5_54}}.

\bibitem{Bergman79}
George~M. Bergman.
\newblock Wild automorphisms of free p.i. algebras, and some new identities.
\newblock Berkeley preprint, Part II, 1979.
\newblock URL:
  \url{https://math.berkeley.edu/~gbergman/papers/unpub/wild_aut.pdf}.

\bibitem{Berkowitz84}
Stuart~J. Berkowitz.
\newblock On computing the determinant in small parallel time using a small
  number of processors.
\newblock {\em Information Processing Letters}, 18(3):147--150, 1984.
\newblock URL:
  \url{https://cs.uwaterloo.ca/~r5olivei/courses/2021-winter-cs487/berkowitz-paper.pdf},
  \href {https://doi.org/10.1016/0020-0190(84)90018-8}
  {\path{doi:10.1016/0020-0190(84)90018-8}}.

\bibitem{BR11}
Jean Berstel and Christophe Reutenauer.
\newblock {\em Noncommutative Rational Series with Applications}, volume 137 of
  {\em Encyclopedia of Mathematics and its Applications}.
\newblock Cambridge University Press, 2011.
\newblock URL:
  \url{https://www-igm.univ-mlv.fr/~perrin/Livres/RationalSeries9April2010.pdf}.

\bibitem{BW05}
Andrej Bogdanov and Hoeteck Wee.
\newblock More on noncommutative polynomial identity testing.
\newblock In {\em 20th Annual IEEE Conference on Computational Complexity
  (CCC)}, pages 92--99, 2005.
\newblock URL: \url{https://www.cs.columbia.edu/~hoeteck/pubs/ncpit-ccc05.pdf},
  \href {https://doi.org/10.1109/CCC.2005.13} {\path{doi:10.1109/CCC.2005.13}}.

\bibitem{CM14}
Dmitry Chistikov and Rupak Majumdar.
\newblock Unary pushdown automata and straight-line programs.
\newblock In {\em 41st International Colloquium on Automata, Languages, and
  Programming (ICALP), Part II}, volume 8573 of {\em Lecture Notes in Computer
  Science}, pages 146--157. Springer, 2014.
\newblock URL: \url{https://arxiv.org/abs/1403.0509}, \href
  {https://doi.org/10.1007/978-3-662-43951-7_13}
  {\path{doi:10.1007/978-3-662-43951-7_13}}.

\bibitem{Drensky21}
Vesselin Drensky.
\newblock Weak polynomial identities and their applications.
\newblock {\em Communications in Mathematics}, 29:291--324, 2021.
\newblock URL: \url{https://cm.episciences.org/9541/pdf}, \href
  {https://doi.org/10.2478/cm-2021-0022} {\path{doi:10.2478/cm-2021-0022}}.

\bibitem{Dusart10}
Pierre Dusart.
\newblock Estimates of some functions over primes without {R.H.}, 2010.
\newblock arXiv:1002.0442.
\newblock URL: \url{https://arxiv.org/abs/1002.0442}.

\bibitem{FJKW14}
Vojt{\v e}ch Forejt, Petr Jan{\v c}ar, Stefan Kiefer, and James Worrell.
\newblock Language equivalence of probabilistic pushdown automata.
\newblock {\em Information and Computation}, 237:1--11, 2014.
\newblock URL:
  \url{https://archive.model.in.tum.de/um/bibdb/kiefer/14FJKW-IC.pdf}, \href
  {https://doi.org/10.1016/j.ic.2014.04.003}
  {\path{doi:10.1016/j.ic.2014.04.003}}.

\bibitem{GGOW16}
Ankit Garg, Leonid Gurvits, Rafael Oliveira, and Avi Wigderson.
\newblock A deterministic polynomial time algorithm for non-commutative
  rational identity testing.
\newblock In {\em 57th Annual IEEE Symposium on Foundations of Computer Science
  (FOCS)}, pages 109--117, 2016.
\newblock URL:
  \url{https://www.math.ias.edu/~avi/PUBLICATIONS/GargGuOlWi_FOCS_2016.pdf},
  \href {https://doi.org/10.1109/FOCS.2016.95}
  {\path{doi:10.1109/FOCS.2016.95}}.

\bibitem{HMU07}
John~E. Hopcroft, Rajeev Motwani, and Jeffrey~D. Ullman.
\newblock {\em Introduction to Automata Theory, Languages, and Computation}.
\newblock Pearson/Addison-Wesley, 3 edition, 2007.

\bibitem{HW15}
Pavel Hrube{\v s} and Avi Wigderson.
\newblock Non-commutative arithmetic circuits with division.
\newblock {\em Theory of Computing}, 11(14):357--393, 2015.
\newblock URL: \url{https://theoryofcomputing.org/articles/v011a014/}, \href
  {https://doi.org/10.4086/toc.2015.v011a014}
  {\path{doi:10.4086/toc.2015.v011a014}}.

\bibitem{IbarraMoran83}
Oscar~H. Ibarra and Shlomo Moran.
\newblock Probabilistic algorithms for deciding equivalence of straight-line
  programs.
\newblock {\em Journal of the ACM}, 30(1):217--228, 1983.
\newblock URL:
  \url{https://csaws.cs.technion.ac.il/~moran/r/PS/ibarraMoranProbSL.pdf}.

\bibitem{IQS18}
G{\'a}bor Ivanyos, Youming Qiao, and K.~V. Subrahmanyam.
\newblock Constructive non-commutative rank computation is in deterministic
  polynomial time.
\newblock {\em Computational Complexity}, 27(4):561--593, 2018.
\newblock URL: \url{https://arxiv.org/abs/1512.03531}, \href
  {https://doi.org/10.1007/s00037-018-0165-7}
  {\path{doi:10.1007/s00037-018-0165-7}}.

\bibitem{Jancar14}
Petr Jan{\v c}ar.
\newblock Equivalences of pushdown systems are hard.
\newblock In {\em 17th International Conference on Foundations of Software
  Science and Computation Structures (FoSSaCS)}, volume 8412 of {\em Lecture
  Notes in Computer Science}, pages 1--28, 2014.
\newblock \href {https://doi.org/10.1007/978-3-642-54830-7_1}
  {\path{doi:10.1007/978-3-642-54830-7_1}}.

\bibitem{Nisan91}
Noam Nisan.
\newblock Lower bounds for non-commutative computation.
\newblock In {\em 23rd Annual ACM Symposium on Theory of Computing (STOC)},
  pages 410--418, 1991.
\newblock \href {https://doi.org/10.1145/103418.103462}
  {\path{doi:10.1145/103418.103462}}.

\bibitem{Schwartz80}
Jacob~T. Schwartz.
\newblock Fast probabilistic algorithms for verification of polynomial
  identities.
\newblock {\em Journal of the ACM}, 27(4):701--717, 1980.
\newblock \href {https://doi.org/10.1145/322217.322225}
  {\path{doi:10.1145/322217.322225}}.

\bibitem{Senizergues01}
G{\'e}raud S{\'e}nizergues.
\newblock {$L(A)=L(B)$?} decidability results from complete formal systems.
\newblock {\em Theoretical Computer Science}, 251(1--2):1--166, 2001.
\newblock URL:
  \url{https://cs.uwaterloo.ca/~breic/teaching/2011cs360/senizergues01.pdf},
  \href {https://doi.org/10.1016/S0304-3975(00)00285-1}
  {\path{doi:10.1016/S0304-3975(00)00285-1}}.

\bibitem{Stirling02}
Colin Stirling.
\newblock Deciding {DPDA} equivalence is primitive recursive.
\newblock In {\em 29th International Colloquium on Automata, Languages and
  Programming (ICALP)}, volume 2380 of {\em Lecture Notes in Computer Science},
  pages 821--832, 2002.
\newblock \href {https://doi.org/10.1007/3-540-45465-9_70}
  {\path{doi:10.1007/3-540-45465-9_70}}.

\bibitem{Volcic18}
Jurij Vol{\v c}i{\v c}.
\newblock Matrix coefficient realization theory of noncommutative rational
  functions.
\newblock {\em Journal of Algebra}, 499:397--437, 2018.
\newblock URL: \url{https://arxiv.org/abs/1505.07472}, \href
  {https://doi.org/10.1016/j.jalgebra.2017.12.009}
  {\path{doi:10.1016/j.jalgebra.2017.12.009}}.

\bibitem{Worrell13}
James Worrell.
\newblock Revisiting the equivalence problem for finite multitape automata.
\newblock In {\em 40th International Colloquium on Automata, Languages, and
  Programming (ICALP), Part II}, volume 7966 of {\em Lecture Notes in Computer
  Science}, pages 422--433. Springer, 2013.
\newblock URL: \url{https://www.cs.ox.ac.uk/james.worrell/multi-tape.pdf},
  \href {https://doi.org/10.1007/978-3-642-39212-2_38}
  {\path{doi:10.1007/978-3-642-39212-2_38}}.

\bibitem{Zippel79}
Richard Zippel.
\newblock Probabilistic algorithms for sparse polynomials.
\newblock In {\em Symbolic and Algebraic Computation (EUROSAM)}, volume~72 of
  {\em Lecture Notes in Computer Science}, pages 216--226, 1979.
\newblock \href {https://doi.org/10.1007/3-540-09519-5_73}
  {\path{doi:10.1007/3-540-09519-5_73}}.

\end{thebibliography}

\appendix
\section{Proof of the finite-field sampling guarantee}\label{app:sampling}
\begin{proof}[Proof of \cref{lem:fingerprint}]
Associate to each gate an unreduced pair of integer polynomials
$(N_g,D_g)$ representing its value. Addition, multiplication, and
reciprocal use, respectively,
\[
 (N_1D_2+N_2D_1,D_1D_2),\qquad
 (N_1N_2,D_1D_2),\qquad (D_1,N_1).
\]
Use subtraction in the first formula when necessary. These pairs have
division-free circuits with sharing and $O(S)$ gates. Inductively
$D_g(0)=1$; at a reciprocal gate, the preceding numerator also has
constant term $1$. Let $E$ be the product of these preceding numerators
over all reciprocal gates. Then $E(0)=1$, and $E(z)\ne0$ guarantees
that every reciprocal is defined at $z$.

For an integer polynomial $P$, write $\|P\|_1$ for the sum of absolute
values of its coefficients. The inequalities
\[
 \|P+Q\|_1\leq\|P\|_1+\|Q\|_1,
 \qquad \|PQ\|_1\leq\|P\|_1\|Q\|_1
\]
and the analogous degree recurrences show that, for an absolute
constant $a$, every output numerator and $E$ satisfy
\begin{equation}\label{eq:height}
 \deg P\leq 2^{a(S+1)},\qquad
 \log_2\max(2,\|P\|_1)\leq 2^{a(S+1)}.
\end{equation}
Increasing $a$ absorbs the product defining $E$. These bounds are
computed from the circuit size, without constructing its polynomials.

If the output is nonzero, choose a nonzero output numerator $N$ and
one nonzero integer coefficient $z$ of $N$. At most
$\log_2|z|\leq2^{a(S+1)}$ primes divide $z$ (and none if $|z|=1$).
Choose a uniformly random prime in $[2^b,2^{b+1})$, with
$b=C(S+1)$ for a sufficiently large absolute constant $C$.
The standard prime-density bound in a dyadic interval is
$\Omega(2^b/b)$ by Dusart's estimates~\cite[Theorem~6.9]{Dusart10}. 
Therefore the probability that $z$ vanishes modulo
the chosen prime is at most $1/16$, after fixing $C$ large enough.
The polynomial $E$ remains nonzero modulo every prime because
$E(0)=1$.

Condition on $z\not\equiv0\pmod p$. Substitute independent uniform
elements of $\F_p$ for the variables. The Schwartz--Zippel
bound~\cite{Schwartz80,Zippel79}, applied to $NE$, gives
\[
 \Pr[N=0\text{ or }E=0]\leq
       (\deg N+\deg E)/p\leq1/16.
\]
Prime generation can use independent uniform integers in the dyadic
interval and deterministic polynomial-time primality
testing~\cite{AKS04}. Stop after a sufficiently large constant times
$b$ trials and declare failure if none is prime. The probability of
this event is at most $1/16$; conditioned on success the first prime
is uniform among primes in the interval. Uniform field sampling uses
rejection sampling, truncated with total failure probability at most
$1/16$. These choices give worst-case polynomial running time and
total failure probability at most $1/4$.

If the rational output is zero over $\Q$, each output numerator is the
zero integer polynomial. At every defined evaluation its reduction
is therefore zero, for every prime. This proves (i).
\end{proof}

\section{Why a constant number of lists can fail}
\label{sec:jump-list-cost}

The factor $p$ in \cref{lem:jump-reduction} is the remaining
cost. A constant factor at every squaring step would suffice for
a polylogarithmic bound. Even for a binary alphabet, however,
there are inputs to this step on which \emph{every} jump word
at the common exponent needs all $m$ lists to have a chance of
surviving. We give an example to distinguish this issue from
the general task of detecting the input.

Take $2\le m\le D$ and use the binary alternant $p_{m-1}$ of
\eqref{eq:alternant-family}, reduced modulo two. Prefix it by
$y^q$ where $q=mD-m(m+1)/2$. The resulting polynomial $f$
has degree $d=mD-1$, so $\lceil(d+1)/D\rceil=m$ as in the
induction. At $t=0$ each list supplies scalar values $\mu_i$
for $x$ and $\lambda_i$ for $y$. Give $X,Y$ these diagonals
and first superdiagonals $h_i,r_i$, respectively, with all
other entries zero. The entry $f(X,Y)_{1m}$ records exactly
the tensors at $t^0$. For a given jump word, take the coefficient
of the product choosing $h_i$ for an $x$ jump and $r_i$ for a
$y$ jump. Indeed each of the $m-1$ forward steps must be used
once in order.

We claim that this entry is
\[
  \lambda_1^q
  \prod_{\substack{1\le i<j\le m\\ j>i+1}}(\lambda_j-\lambda_i)
  \prod_{i=1}^{m-1}
       \big((\lambda_{i+1}-\lambda_i)h_i
                     +(\mu_i-\mu_{i+1})r_i\big).
\]
To see this, work first with independent diagonal entries.
Choose a unit upper triangular matrix $S$ with $S^{-1}YS$
diagonal by solving for its eigenvectors. From $YS=S\diag(\lambda_i)$
we have $S_{i,i+1}=r_i/(\lambda_{i+1}-\lambda_i)$. Thus the
first superdiagonal of $S^{-1}XS$ is
$h_i+(\mu_i-\mu_{i+1})S_{i,i+1}$. In this basis the alternant
assigns to each nondecreasing sequence of $m$ visited indices the
Vandermonde determinant on its diagonal entries of $Y$. Repeated
indices give zero. Only the sequence $1,\ldots,m$ survives,
using precisely the first superdiagonal of the transformed $X$.
Multiplication by the initial $Y^q$ supplies $\lambda_1^q$.
Conjugation back fixes $E_{1m}$. Cancelling the adjacent factors
of the Vandermonde gives the displayed polynomial, which therefore
holds under arbitrary specializations.

The coefficient of $\prod_i h_i$ is generically nonzero, so
$e=0$ for every block order $B$. Two equal lists kill the entire
display. For nonadjacent visits a factor of the first product
vanishes, and for adjacent visits both differences in a factor
of the second product vanish. Hence fewer than $m$ lists kill
every coefficient in \eqref{eq:jump-pairs} for this choice of
$m$. This limitation concerns one step with the prescribed
number of jumps. It gives no obstruction to the Moore bound
itself, as the state count in \cref{prop:alternant-family}
illustrates.

\section{Proof of the bounded-width theorem}\label{app:bounded-width}

Write the layer transfers as rectangular matrices $A_i$ of homogeneous
linear forms in the letters. Their product $M=A_1\cdots A_d$ computes
the ABP when its endpoint dimensions are one. We allow all dimensions,
including the endpoints, to range up to $w$. Thus a prefix, a suffix,
or a product stopped at a cut is another instance of the same problem.
The same tuple of letter matrices is used throughout a test.

\subsection{How to compare tests of different sizes}

At order $q$ substitute independent generic $q$-square matrices for
the letters. A state coordinate is now a block of $q$ ordinary
coordinates. For a matrix $T$ of word polynomials let
\[
 r_q(T)=\frac{\operatorname{rank}T(X)}{q},\qquad
 r_*(T)=\max_{m\ge1}r_m(T).
\]

We first justify that these quantities count whole state coordinates.
All ranks below are generic; extending the ground field does not
change them, since they are determined by polynomial minors.

\begin{lemma}[Integral ranks and one layer]\label{lem:width-one-layer}
The numbers $r_q(T)$ are integers. Block row and column elimination
at order $q$ can be performed over a division algebra, with rank
$r_q(T)$. For one layer $A$, $r_q(A)=r_*(A)$ at every
$q\ge r_*(A)+1$.
\end{lemma}
\begin{proof}
Here is a representation giving the division algebra calculation.
Over the field $E=K(v_1,\ldots,v_q)((t))$ of Laurent series, let
$\sigma$ cycle the independent $v_i$ and fix $t$. 
Write
$D_c=\operatorname{diag}(c,\sigma c,\ldots,\sigma^{q-1}c)$.
Let $S$ have ones on the superdiagonal and $t$ in the bottom left
corner (for $q=1$, take $S=(t)$). Then
$SD_c=D_{\sigma c}S$ and $S^q=tI$. The matrices
$\sum_{j=0}^{q-1}D_{c_j}S^j$ form an algebra. For a nonzero sum
give its $j$-th nonzero term weight $q\operatorname{ord}_t(c_j)+j$.
The minimum is unique because the residues modulo $q$ differ.
When multiplying two sums their minimum weights add: cycling a
coefficient preserves its valuation and replacing $S^q$ by $tI$
preserves weight. Thus a product of nonzero sums is nonzero.
The algebra has finite dimension over the central field
$K(v_1,\ldots,v_q)^{\langle\sigma\rangle}((t))$, since the cyclic
group is finite. Injective multiplication on a finite-dimensional
algebra is surjective, so every nonzero element is invertible.

The $q^2$ matrices $D_{v_1^i}S^j$, $0\le i,j<q$, form a basis of
$M_q(E)$ over $E$: for fixed $j$ their entries on the corresponding
cyclic diagonal form a Vandermonde matrix up to nonzero powers of $t$.
For each letter take a linear combination of this basis with fresh
independent scalar coefficients. We may adjoin these scalars to $K$
at the outset, fixing them under $\sigma$; the same division argument
applies. By the invertible change of coordinates, substitution gives
the same ranks as independent generic matrix entries. Gaussian
elimination over the division algebra now gives one $q$-square
invertible block per pivot. In particular a matrix of normalized rank
$r$ has an invertible submatrix on $r$ state rows and $r$ state columns.
This reasoning also applies to concatenations of polynomial matrices.

For a single layer take such a submatrix at order $q$ with $r=r_q(A)$.
Delete the last $q-m$ coordinates of every state on each side.
The remaining submatrix is a test at order $m$: the entries of a
linear form restrict to the same linear form in the smaller letter
matrices. Deletion loses at most $2(q-m)r$ ordinary ranks. Hence
$m r_m(A)\ge nr-2(q-m)r$. If $r=r_*(A)$ and $m=q-1>r$, the
integer $r-r_m(A)$ is at most $r/m<1$. It is therefore zero.
Arbitrarily large multiples of a maximizing order still maximize
rank, by taking block diagonal copies of the test. Descending one
order at a time proves the claim.
\end{proof}

In fact, for every product (and every polynomial matrix) the block
diagonal test gives
\begin{equation}\label{eq:width-sum}
 (a+b)r_{a+b}(T)\ \ge\ a r_a(T)+b r_b(T).
\end{equation}
We shall compare an order with its multiples using this inequality.

\subsection{An integer at each cut}
At a cut $i$ let $w_i$ be its width and write $M=P_i S_i$ for the
prefix and suffix products. At order $q$ put
\[
 \ell_i=r_q(P_i)+r_q(S_i)-r_q(M),\qquad
 c_i=2w_i-\ell_i,\qquad c_q(M)=\max_{0<i<d}c_i .
\]

Use zero for the empty maximum. The rank inequality for a product
gives $\ell_i\le w_i$, so $c_i\ge w_i$. Shortening either end of
the product cannot increase $c_i$ at a retained cut. Indeed for
three maps $A,T,B$,
\[
 \operatorname{rank}T-\operatorname{rank}TB
 \ \ge\ \operatorname{rank}AT-\operatorname{rank}ATB:
\]
the row space of $AT$ is contained in that of $T$, so it can lose
no more dimensions on applying $B$. Applying this inequality at
the cut proves the assertion, with its column version for the other end.

We prove by induction on the integer $L\ge0$ that
\begin{equation}\label{eq:width-induction}
 q\ge (w+1)2^L,\quad c_q(M)\le L
 \quad\Longrightarrow\quad r_q(M)=r_*(M).
\end{equation}

For length at most one this follows from \cref{lem:width-one-layer}
(the empty product is the identity). At $L=0$ a positive-dimensional
internal cut is impossible, and a product through a zero space is zero.
For $L>0$ suppose the assertion fails, and at that $q$ choose a failing
product of least length. Every proper consecutive subproduct attains
its maximum at $q$, by minimality and the shortening inequality.
Put $b=\lfloor q/2\rfloor$ and $a=q-b$.

\emph{The ranks of every interval, including the whole product, agree
at $a,b,q$.} To see this, suppose some interval has smaller rank at
one of the half orders than at $q$ and choose a shortest such interval
at that order. Its proper parts have the same ranks as at $q$: they
cannot gain since they already attain their maxima there. At every
internal cut its whole rank has dropped by at least one, so $\ell_i$
increases and $c_i$ drops by at least one. Formula
\eqref{eq:width-induction} at $L-1$ applies at this half order and
rules out the drop. The one-layer case is covered by
\cref{lem:width-one-layer}. Thus neither half order can lose rank.
Proper intervals cannot gain, and for $M$ a gain at either half order
would contradict \eqref{eq:width-sum}.

Write $p,u_i,s_i$ for the common ranks of $M,P_i,S_i$ and set
$x_i=u_i-p$, $y_i=s_i-p$. Choose a maximizing order $e$ for $M$
that is a multiple of $a,b,q$, using \eqref{eq:width-sum}.
Since $r_e(M)>p$ and each proper part already has maximum rank,
both $x_i$ and $y_i$ are positive at every internal cut.

\subsection{The crossing test}
Run two independent generic tests $X,Z$ of orders $b,a$. At cut $i$
look at all rows $uP_i(X)$ with $uM(X)=0$. Restrict each row to the
$w_i$ entries at its first matrix coordinate. Let $E_i$ be the
smallest row space over the ground field containing these restricted
rows after scalar extension. Concretely, clear denominators in a
basis of kernel trajectories and span the coefficient rows in the
test variables. Define a ground-field column space $F_i$ in the same
way from the first-coordinate parts of
\[
   S_i(Z)\ker M(Z)=\operatorname{col}S_i(Z)\cap\ker P_i(Z).
\]
At other coordinates the same spaces work, by permutation symmetry.
The full row and column trajectory spaces have dimensions $bx_i$ and
$ay_i$. Consequently $\dim E_i\ge x_i$ and $\dim F_i\ge y_i$.

We claim $E_iF_i=0$. Let $H$ be the $b$-by-$a$ matrix with its
only one at $(1,1)$. For each letter $c$ substitute the matrix
\[
   \begin{pmatrix}tX_c&tX_c H\\0&Z_c\end{pmatrix}.
\]
The two diagonal products already contribute ordinary rank
$bp+ap=np$, the generic maximum at order $q$. An off-diagonal
pairing between a left kernel row of $M(X)$ and a right kernel
column of $M(Z)$ must therefore be zero: eliminating the diagonal
pivots would otherwise leave another pivot. Its coefficient of
$t^i$ comes from crossing at the $i$-th letter. It is the product
of the restricted row of $uP_i(X)$ and the restricted column of
$S_i(Z)v$. Extracting coefficients in the independent variables
of $X$ and $Z$ gives the claim.

\subsection{Choosing the projections}
At a cut, let $V$ consist of $h$ independent ground-field columns.
For a left inverse $J$ insert the projection $\Pi=I-VJ$.
It removes $h$ state dimensions: factor it through a basis of its
image and absorb the two constant factors into the neighboring
layers. Every row annihilating $V$ is fixed. We also use the dual
projection $I-JR$ for a full row matrix $R$ and a right inverse $J$.

Here are the details that let us choose the projections at many cuts
at once. At a fixed order use the division algebra of
\cref{lem:width-one-layer} for all the following dimension counts.
If $S$ is a suffix and $\operatorname{rank}[V,S]\ge h+t$, then $t$
generic combinations $SC$ of its output columns are independent
modulo $V$. If the whole product has rank at least $t$, we may require
$MC$ to be independent as well. A single generic $C$ meets finitely
many such conditions: each is witnessed by a nonzero ordinary minor
after expanding the blocks. At a cut where $SC$ is independent
modulo $V$, extend the columns of $[V,SC]$ to a basis to choose $J$
with $JV=I$ and $JSC=0$. With these choices at every cut, $\Pi$
fixes the desired suffix columns. Starting at the output and working
backwards shows that the entire modified product takes $C$ to $MC$.
Transposition, with row and column roles interchanged, gives the
corresponding assertion for prefixes.

These auxiliary maps may initially have entries in the division
algebra at one order. The projections actually inserted must have
scalar entries and serve all required orders. 
To see why this is possible, put $V$ into the form of the first $h$
coordinate columns by a constant change of basis. Then $J=[I_h,H']$
with $H'$ free. Each free entry $z$ of any one projection occurs only
once in the product, so, holding all other entries fixed, every matrix
whose rank we want to preserve has the form $A+BzC'$ for one block
column $B$ and one block row $C'$. The same holds for the entries of
the combination matrix $C$ chosen above. The following lemma, applied
to all these entries at once, replaces them by central scalars.

For a field $F$ write $\mathcal D_q(F)$ for the division algebra
constructed in the proof of \cref{lem:width-one-layer} at order $q$
over the ground field $F$, that is, inside $M_q(F(v_1,\ldots,v_q)((t)))$.
If $F\subseteq F'$, then $\mathcal D_q(F)\subseteq\mathcal D_q(F')$,
and the rank of a matrix over $\mathcal D_q(F)$ does not change when it
is regarded over $\mathcal D_q(F')$, because Gaussian elimination over
the smaller division algebra already exhibits it.

\begin{lemma}[Generic central entries]\label{lem:width-central}
Let $F$ be a field and $\zeta_1,\ldots,\zeta_r$ independent
indeterminates. For $j=1,\ldots,J$ let $q_j\ge1$, and let $T_j(z)$ be a
matrix over $\mathcal D_{q_j}(F)$ whose entries are noncommutative
polynomial expressions in $z=(z_1,\ldots,z_r)$ such that, for each $i$,
$T_j=A+Bz_iC'$ with a single column $B$, a single row $C'$, and $A,B,C'$
not involving $z_i$. Suppose that for each $j$ some
$a^{(j)}\in\mathcal D_{q_j}(F)^r$ satisfies
$\operatorname{rank}T_j(a^{(j)})\ge\rho_j$. Then
$\operatorname{rank}T_j(\zeta_1,\ldots,\zeta_r)\ge\rho_j$ over
$\mathcal D_{q_j}(F(\zeta_1,\ldots,\zeta_r))$ for every $j$.
\end{lemma}
\begin{proof}
We replace the variables one at a time. Put
$F_i=F(\zeta_1,\ldots,\zeta_{i-1})$ and suppose that, for every $j$,
the assignment $(\zeta_1,\ldots,\zeta_{i-1},a^{(j)}_i,\ldots,a^{(j)}_r)$
has entries in $\Delta_j=\mathcal D_{q_j}(F_i)$ and attains rank at
least $\rho_j$. It suffices to show that replacing $a^{(j)}_i$ by
$\zeta_i$ does not decrease any of these ranks. Fix $j$, write
$\Delta=\Delta_j$, $\zeta=\zeta_i$ and $a=a^{(j)}_i$, and write the
matrix as $M+Bz_iC'$ with $M,B,C'$ over $\Delta$.

First, $\zeta+\alpha\ne0$ for every $\alpha\in\Delta$: the entries of
$\alpha$ are Laurent series with coefficients in $F_i(v_1,\ldots,v_q)$,
whereas $\zeta I$ has the constant entry $\zeta\notin F_i(v_1,\ldots,v_q)$
on its diagonal. If $B=0$ or $C'=0$ there is nothing to prove.
Otherwise choose invertible matrices $P,Q$ over $\Delta$ with $PB=e_1$
and $C'Q=e_1^{\mathsf T}$. Since $\zeta$ is central,
$P(M+BxC')Q=N+xE_{11}$ with $N=PMQ$, for $x\in\{a,\zeta\}$.
Let $\rho'$ be the rank of $N$ with its first row and column deleted.
Pivot on that complementary rectangle by row and column operations
over $\Delta$ that do not use the first row or column as pivots. These
operations change the corner entry only by adding an element
$\alpha\in\Delta$ that does not depend on $x$. The result is the direct
sum of an invertible block of size $\rho'$ and a matrix
\[
  \begin{pmatrix} x+\alpha & u\\ v & 0\end{pmatrix}
\]
with a row $u$ and a column $v$ over $\Delta$, and zeros elsewhere. Its
rank is $\rho'+2$ if $u\ne0\ne v$, it is $\rho'+1$ if exactly one of
$u,v$ is nonzero, and otherwise it is $\rho'+[x+\alpha\ne0]$. Since
$\zeta+\alpha\ne0$, the value $x=\zeta$ attains the largest of these
ranks. Over $\mathcal D_{q_j}(F_{i+1})\supseteq\Delta$ the ranks for
$x=a$ are unchanged, so the rank does not decrease.
\end{proof}

Apply \cref{lem:width-central} to the free entries of all projections
and of the combination matrix $C$, with one requirement for each cut,
rank bound and order used below. Since the $\zeta_i$ are central, the
resulting projections are constant matrices over the purely
transcendental extension $F(\zeta_1,\ldots,\zeta_r)$ of the ground
field, and the same projections serve every order. Only rank
inequalities need to survive this replacement.
Induction applies over the extension too. A prefix ending at a
projected cut can be measured through the full projection, since the
remaining factor of its rank factorization has full row rank. The
dual convention applies to suffixes.

\subsection{Reducing all remaining cuts}
Regard a constant basis matrix for $F_i$ as a block matrix at any
order by tensoring it with the identity. Compare its columns with
those of $S_i$ at the maximizing order $e$.

\paragraph*{Case 1: no cut has $\operatorname{col}F_i\subseteq
 \operatorname{col}S_i$ at order $e$.}
At every cut choose $y_i$ independent columns $V_i$ in $F_i$
including one outside $\operatorname{col}S_i$ at $e$. Then
\[
 r_e([V_i,S_i])\ge s_i+1=y_i+p+1,\qquad
 r_b([V_i,S_i])\ge s_i=y_i+p.
\]
Insert projections $I-V_iJ_i$. The simultaneous choice just proved
keeps rank at least $p+1$ at $e$ and at least $p$ at $b$.
At $b$, every original left-kernel trajectory is fixed by all the
projections, since its rows at each coordinate belong to $E_i$ and
$E_iV_i=0$. Hence the new rank at $b$ is exactly $p$.
At cut $i$ these trajectories still span $x_i$ normalized dimensions
in the prefix image killed by the suffix. Thus the new prefix has
rank at least $p+x_i$ and the new suffix has rank at least $p$.
Writing hats for the new parameters gives
\[
 \widehat\ell_i\ge p+x_i=\ell_i-y_i,\qquad
 \widehat c_i\le 2(w_i-y_i)-(\ell_i-y_i)=c_i-y_i .
\]
Since every $y_i\ge1$, the projected product still misses rank at
$b$ but meets the induction hypotheses for $L-1$, a contradiction.

\paragraph*{Case 2: there is a cut $i$ with
 $\operatorname{col}F_i\subseteq\operatorname{col}S_i$ at $e$.}
Containment also holds at $a,b,q$. Indeed the normalized rank of
$[F_i,S_i]$ at a divisor of $e$ is at most its rank $s_i$ at $e$
by block diagonal copies, and $S_i$ alone has rank $s_i$ there.
Stop the product at $i$ with output $F_i$, absorbing it in the last
linear step. Denote the result by $M'=P_iF_i$ and put $f_i=\dim F_i$.
If $f_i=s_i$, the column spaces of $F_i$ and $S_i$ agree at $q,e$.
All earlier suffix images and the whole rank are unchanged at these
orders. We have found a shorter failure at $q$ with $c_q(M')\le L$,
contrary to minimality.

If $f_i<s_i$, the columns of $F_i$ at $a$ contain the entire space
$G_i=\operatorname{col}S_i\cap\ker P_i$ there, by construction of
$F_i$. They lie inside $\operatorname{col}S_i$, so
$r_a(M')=p'=f_i-y_i=p-(s_i-f_i)<p$. At $e$ the corresponding
intersection has normalized dimension $s_i-r_e(M)\le y_i-1$.
Thus $r_e(M')\ge p'+1$. At cut $i$ the right-kernel trajectories of
$M'$ at $a$ fill exactly $G_i$. At each earlier cut $j$ they fill
the same space $G_j$ as those of $M$, since multiplying $G_i$ by
$A_{j+1}\cdots A_i$ gives $G_j$. Its normalized dimension is $y_j$.

At every earlier cut choose $x_j$ independent rows $R_j$ of $E_j$
and insert the dual projection $I-J_jR_j$. At $a$ keep all prefixes
of rank at least $p$: their original ranks $p+x_j$ suffice to
preserve $p$ independent rows modulo $R_j$. At $e$ keep whole rank
at least $p'+1$. The same $p'+1$ generic input rows can survive all
the prefixes modulo $R_j$ since $p'+1\le p$. The simultaneous choice
argument gives both requirements. At $a$ the projections fix all the
original right-kernel trajectories because $R_jG_j=0$. Hence the
new whole rank $p''$ is at most $p'$, and at each cut $j$ the suffix
has rank at least $p''+y_j$: its column image still has $y_j$
dimensions killed by the prefix. Together with the prefix bound this
gives $\widehat\ell_j\ge p+y_j=\ell_j-x_j$, so
$\widehat c_j\le c_j-x_j\le L-1$. The truncated product again fails
at a half order where induction requires full attainable rank.
This completes the proof of \eqref{eq:width-induction}.

\paragraph*{Returning to a polynomial.}
If any product misses rank at $q\ge(w+1)4^{w-1}$, choose a shortest
consecutive subproduct missing its own maximum there. Every single
layer attains its maximum at this order by \cref{lem:width-one-layer}. Thus the
shortest failure has an internal cut, and at each such cut both
parts attain their maxima. Their ranks are each at least one more
than the rank $p$ of the subproduct, since its attainable rank exceeds
$p$. Hence $\ell_i\ge p+2\ge2$ and $c_i\le2w-2$ throughout.
Equation~\eqref{eq:width-induction} at $L=2w-2$ gives a contradiction.
Finally, a nonzero polynomial has positive attainable rank: the path
spelling any word with nonzero coefficient isolates that coefficient.
It therefore has positive generic rank at order $(w+1)4^{w-1}$.
A nonzero generic entry has a nonzero specialization over the infinite
ground field. This proves \cref{thm:bounded-width}.

\section{Fixed-dimension identities of algebraic series}
\label{app:algebraic-series}

This appendix separates matrix detection from identity testing for
recursive pushdown summaries. The identity test below is a consequence
of the commutative algebraic-series algorithm of
Balaji, Clemente, Nosan, Shirmohammadi, and Worrell~\cite{BCNSW23}.
It does not supply a bound on the detecting dimension for DPDAs.
We work in characteristic zero and measure integer coefficients by
their binary encoding length.

\subsection{Proper systems and generic matrix substitution}

A \emph{proper quadratic presentation} consists of equations
\begin{equation}\label{eq:proper-nc-system}
 S_i=\alpha_i x+\beta_i y+
       \sum_{j,\ell=1}^{m}\gamma_{i,j,\ell}S_jS_\ell
       \qquad(1\leq i\leq m),
\end{equation}
with integer coefficients, and an output
$f=c+\sum_i\lambda_i S_i$, with $c,\lambda_i\in\Z$.
The unknowns denote series with zero constant term.
Coefficients of degree one are specified by the linear terms in
$x,y$, and coefficients of each larger degree are determined by
smaller degrees in the two factors of a product. Thus there is a
unique solution with zero constant terms. Equivalently, iteration
from the zero tuple converges coefficientwise to that solution.
The size $s$ counts the equations, their nonzero monomials, and all
coefficient bits; in particular $m\leq s$.

For a commutative polynomial system $Z_i=P_i(\boldsymbol\xi,Z)$,
\emph{properness} means that the coefficients of the constant and
linear monomials in $Z$ vanish at $\boldsymbol\xi=0$.
Such a system likewise has a unique solution with zero constant
terms, called its \emph{strong solution}.

\begin{theorem}[{Commutative algebraic-series zeroness~\cite[Theorem~2]{BCNSW23}}]
\label{thm:commutative-algebraic-zero}
Given a proper polynomial system over integer coefficients,
zeroness of a designated component of its strong solution belongs
to $\coRP^{\mathsf{PP}}$, and hence to $\PSPACE$.
The polynomials are given explicitly, with coefficients and
exponents encoded in binary.
\end{theorem}

Here $\mathsf{PP}$ is the class of polynomial-time majority
computations, and $\coRP^{\mathsf{PP}}$ denotes one-sided randomized
polynomial time with a $\mathsf{PP}$ oracle. In particular, this is
not an ordinary $\coRP$ bound.

\begin{theorem}[Testing a supplied matrix dimension]
\label{thm:algebraic-fixed-dimension}
Given a presentation \eqref{eq:proper-nc-system} and $k\geq1$ in
unary, deciding $f\in\PI_k$ reduces in deterministic time
$\poly(s,k)$ to commutative algebraic-series zeroness. Consequently
the problem belongs to $\coRP^{\mathsf{PP}}$ and is decidable in
deterministic space $\poly(s,k)$.
\end{theorem}
\begin{proof}
If $c\ne0$, then $f\notin\PI_k$, so suppose $c=0$.
Let $X=(\xi_{ab})$ and $Y=(\eta_{ab})$ be generic $k\times k$
matrices: all $2k^2$ entries are distinct commuting indeterminates.
Replacing each $S_i$ by a matrix $Z_i=(z_{i,ab})$ gives the scalar
equations
\begin{equation}\label{eq:lifted-algebraic-system}
 z_{i,ab}=\alpha_i\xi_{ab}+\beta_i\eta_{ab}
    +\sum_{j,\ell}\gamma_{i,j,\ell}
       \sum_{h=1}^{k}z_{j,ah}z_{\ell,hb}.
\end{equation}
There are $mk^2$ unknowns and $O(sk^3)$ monomial occurrences.
Their total encoding length is polynomial in $s,k$.
The constant terms in the unknowns vanish at $\xi=\eta=0$,
and there are no linear terms in the unknowns. Thus the system is
proper in the sense of \cref{thm:commutative-algebraic-zero}.

The substitution
\[
 \operatorname{ev}_k:\Z\langle\!\langle x,y\rangle\!\rangle
       \longrightarrow M_k(\Z[[\boldsymbol\xi,\boldsymbol\eta]])
\]
is well defined: each letter has total degree one, so only finitely
many words contribute to any prescribed total degree. It preserves
addition, ordered multiplication, and coefficientwise limits of
the successive approximants. The strong solution of
\eqref{eq:lifted-algebraic-system} is therefore exactly
$z_{i,ab}=(\operatorname{ev}_k S_i)_{ab}$.
This identifies the intended formal solution without selecting
among numerical roots of the polynomial equations.

Introduce $k^2$ fresh commuting indeterminates $t_{ab}$ and one
additional unknown $z_*$, with equation
\begin{equation}\label{eq:algebraic-output-marker}
 z_* = \sum_{a,b=1}^{k}t_{ab}\sum_i\lambda_i z_{i,ab}.
\end{equation}
The coefficients of its linear terms are in the ideal generated
by the indeterminates, so the enlarged system is still proper.
The preceding equations do not involve $t_{ab}$. Their independence
therefore gives
\[
 z_*=0
 \quad\Longleftrightarrow\quad
 (\operatorname{ev}_k f)_{ab}=0\ \text{for every }a,b.
\]
Finally, the total-degree-$d$ part of $\operatorname{ev}_k f$ is
the ordinary generic matrix evaluation of $f_d$. Over $\Q$, a
polynomial vanishes on all rational matrix tuples exactly when
its generic evaluation is zero. Hence $z_*=0$ is equivalent to
$f\in\PI_k$. Apply \cref{thm:commutative-algebraic-zero} to the
single designated component $z_*$.
\end{proof}

The markers in \eqref{eq:algebraic-output-marker} preserve all
matrix entries; replacing them by a trace would be unsound.
For example, $xy-yx$ has identically zero trace at every matrix
size, but is not an identity of $M_2$. The construction is entirely
formal: it neither sums an infinite series at numerical matrices
nor truncates it at a supplied degree.

\subsection{A polynomial-size presentation for DPDAs}

We use final-state acceptance: a word is accepted if the run reaches
a final control state after consuming the entire word, possibly
after additional epsilon steps.

\begin{lemma}[Multiplicity-preserving normalization]
\label{lem:dpda-proper-presentation}
From a binary DPDA $A$ of description size $n$, possibly with
epsilon transitions, one can compute in polynomial time a
presentation \eqref{eq:proper-nc-system} with nonnegative integer
coefficients and a designated component $S_A$ such that
\[
 \chi_A=e_A+S_A,\qquad e_A=\one[\eps\in L(A)].
\]
Its number of unknowns and total coefficient bit length are
polynomial in $n$.
\end{lemma}
\begin{proof}
First construct a polynomial-size unambiguous context-free grammar
for $L(A)$, using the standard pushdown-to-grammar construction
\cite[Sections~6.3 and~6.4]{HMU07}. We spell out two details needed
for multiplicities and size. A right endmarker $\#$ permits a
unique accepting computation: buffer the next input symbol in
finite control, simulate the original deterministic epsilon
steps, and, when the buffered symbol is $\#$, drain the stack at
the first accepting configuration. If no such configuration is
reached, the input is rejected. Before the endmarker, accepting
configurations do not trigger a drain. Thus the machine accepts
$w\#$ exactly when $w\in L(A)$ and has one accepting computation
for each such word, even if the original epsilon tail visits
several accepting configurations.

Normalize pushes to length at most two, using forced intermediate
control states, before applying the grammar construction.
Its nonterminals $[pBq]$ describe computations that remove the
top stack symbol $B$, taking control state $p$ to $q$ without
accessing the lower stack beforehand. The intermediate control
states in the productions are uniquely fixed by a computation.
There are only polynomially many productions after this push
normalization, and parse trees correspond to accepting
computations. Erase the unique final endmarker in the grammar;
the map $w\#\mapsto w$ is injective on its language, so
unambiguity is preserved. A protected bottom symbol ensures that
empty-stack acceptance occurs only in the drain phase.

Trim the grammar and binarize its productions, isolating terminals
in separate nonterminals when necessary. These operations
preserve parse trees up to their forced auxiliary nodes. Its
productions now have forms $B\to CD$, $B\to C$,
$B\to x$, $B\to y$, and $B\to\eps$.
Every useful nonterminal is unambiguous: two derivations from
one such nonterminal could be embedded in a productive start
context to contradict unambiguity at the start symbol.
Consequently its nullable multiplicity $e_B$ is either zero or
one and can be computed by ordinary nullability analysis.

Write its derivation-count series as $G_B=e_B+R_B$.
Substitute this expression in the grammar equations and subtract
the constant terms. In vector notation the result is
\begin{equation}\label{eq:nullable-normalization}
 R=L(x,y)+CR+Q(R,R),
\end{equation}
where $L$ is linear in the terminals, $C$ is a nonnegative
integer matrix, and $Q$ is quadratic. An edge of $C$ records
either a unit production or a binary production whose other
child derives the empty word. A directed cycle would give a
nonempty derivation from a useful nonterminal back to itself
with only nullable material outside it. Iterating this derivation
and then completing it productively would give infinitely many
parse trees for the same word. Thus the graph of $C$ is acyclic.

If the grammar has $m$ nonterminals, then $C^m=0$.
Multiplying \eqref{eq:nullable-normalization} by
$D=I+C+\cdots+C^{m-1}$ yields
\[
 R=DL(x,y)+DQ(R,R),
\]
which has form \eqref{eq:proper-nc-system} and exactly the same
solutions as \eqref{eq:nullable-normalization}. The entries of
$D$ count paths in a finite acyclic multigraph. They may be
exponentially large, but have polynomial bit length and are
computable in polynomial time. The expanded list of quadratic
monomials also has polynomial size. Finally the start component
counts each nonempty accepted word once, proving the claim.
The empty-language case uses the identically zero component.
\end{proof}

Taking disjoint presentations for two DPDAs and subtracting their
designated outputs gives an immediate consequence.

\begin{corollary}[DPDA equivalence modulo a matrix identity]
\label{cor:dpda-fixed-dimension}
Given binary DPDAs $A,B$ of total size $n$ and $k\geq1$ in unary,
the problem
\[
 \chi_A-\chi_B\in\PI_k
\]
belongs to $\coRP^{\mathsf{PP}}$ and is decidable in deterministic
space $\poly(n,k)$.
\end{corollary}

Determinism is used in \cref{lem:dpda-proper-presentation} to
identify derivation counts with characteristic coefficients.
\Cref{thm:algebraic-fixed-dimension} itself allows signed
coefficients and does not use determinism.

\subsection{Conditional bounds and the size of a distinguishing word}

Suppose that an explicit function $g(n)\geq1$ satisfies
\begin{equation}\label{eq:dpda-matrix-bound}
 L(A)\ne L(B)\quad\Longrightarrow\quad
 \chi_A-\chi_B\notin\PI_{g(n)}
\end{equation}
for all binary DPDAs of total size at most $n$.
For the algorithm, use a specified polynomial, exponential, or
fixed-height tower expression upper-bounding $g(n)$.
The classes $\PI_k$ decrease with $k$, so testing that larger
dimension also decides actual language equivalence.
In particular, \cref{cor:dpda-fixed-dimension} gives
\[
 \begin{array}{c|c}
 \text{assumed bound on }g(n)&\text{equivalence upper bound}\\ \hline
 n^{O(1)}&\coRP^{\mathsf{PP}}\subseteq\PSPACE\\
 2^{n^{O(1)}}&\mathsf{EXPSPACE}.
 \end{array}
\]
Any explicit fixed-height exponential-tower bound on $g$ gives an
elementary algorithm. No such bound is proved here, and
\eqref{eq:dpda-matrix-bound} is an additional hypothesis about
recursive machines, not a consequence established here of the
Moore or Bogdanov--Wee conjectures.

There is also a quantitative relation to the shortest
distinguishing-word problem. For a nonzero series $f$, let
$\operatorname{ord}(f)=\min\{|w|:f(w)\ne0\}$, 
and, when $f\notin\PI_k$, let
\[
 \operatorname{ord}_k(f)=\min\{d:f_d\text{ is not an identity of }M_k\}.
\]
Always $\operatorname{ord}(f)\leq\operatorname{ord}_k(f)$; low-degree components can vanish
after matrix substitution.

\begin{lemma}[{Order bound for algebraic series~\cite[Corollary~20(1), full version]{BCNSW23}}]
\label{lem:algebraic-order}
There is an absolute constant $C$ such that a nonzero designated
component of the strong solution of a proper commutative system
with $\ell$ unknowns and total polynomial degree at most $d\geq2$
has a nonzero coefficient of total degree at most $d^{C\ell^2}$.
\end{lemma}

\begin{proposition}[Dimension versus first detection degree]
\label{prop:algebraic-detection-degree}
Let $f$ have presentation \eqref{eq:proper-nc-system} with $m$
unknowns and zero constant term. If $f\notin\PI_k$, then
\[
 \operatorname{ord}(f)\leq\operatorname{ord}_k(f)
       \leq 2^{C(mk^2+1)^2}-1
\]
for an absolute constant $C$.
\end{proposition}
\begin{proof}
The system \eqref{eq:lifted-algebraic-system} together with
\eqref{eq:algebraic-output-marker} is proper, has $mk^2+1$
unknowns, and has total degree at most two, counting both its
indeterminates and unknowns. Its designated nonzero series
$z_*$ has order exactly $\operatorname{ord}_k(f)+1$: generic matrix entries
preserve word degree, and each independent marker contributes
one further degree. Apply \cref{lem:algebraic-order}.
\end{proof}

For all inequivalent pairs of total description size at most $n$,
let $K(n)$ be the maximum of $\kappa(\chi_A-\chi_B)+1$, and let
$L(n)$ be the maximum length of a shortest distinguishing word.
For a pair first distinguished at length $d$, the degree-$d$ component
of its difference series is nonzero. By \cref{thm:amitsur-levitzki},
dimension $\lfloor d/2\rfloor+1$ detects it. Combining this with
\cref{lem:dpda-proper-presentation,prop:algebraic-detection-degree}
gives, for a fixed polynomial $p$,
\begin{equation}\label{eq:dpda-dimension-length}
 K(n)\leq\lfloor L(n)/2\rfloor+1,
 \qquad
 L(n)\leq 2^{C(p(n)K(n)^2+1)^2}.
\end{equation}
Pairs distinguished by the empty word satisfy these bounds
directly. Thus $K(n)$ has an elementary upper bound if and only
if $L(n)$ does. An exponential dimension bound would in
particular imply a doubly exponential distinguishing-word bound.
The reduction provides a different algebraic formulation of this
open quantitative problem; it does not bypass its witness-length
consequences.

\end{document}